\documentclass[12pt, reqno]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumerate}
\usepackage{xcolor}
\usepackage[colorlinks=true, linkcolor=blue, citecolor=blue, urlcolor=blue]{hyperref}
\usepackage[expansion=false]{microtype}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\D}{\mathbb{D}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\N}{\mathbb{N}}

\newcommand{\cR}{\mathcal{R}}
\newcommand{\Hol}{\mathcal{H}\mathrm{ol}}

\newcommand{\norm}[1]{\lVert #1\rVert}

\newcommand{\inn}[2]{\langle #1,#2\rangle}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\id}{id}

\numberwithin{equation}{section} \title[Embeddings, Integral and Composition Operators on $D_K^s$]{Embeddings, Integral Operators, and Composition Operators on Dirichlet  Morrey Type Spaces $D_K^s$}


\begin{document} \raggedbottom

\author{Wujun Cao, Zhouyuan Jiang,  Songxiao Li and Xiangling Zhu}
	
 \address{Wujun Cao: Department of Mathematics, Shantou University, 515063, Shantou, Guangdong, P.R. China.}
\email{24wjcao@stu.edu.cn}

\address{Zhouyuan Jiang: Department of Mathematics, Shantou University, 515063, Shantou, Guangdong, P.R. China.}
\email{25zyjiang@stu.edu.cn}

\address{Songxiao Li\\   Department of Mathematics, Shantou University, Shantou 515063, Guangdong, P.R. China.  }
\email{jyulsx@163.com}

\address{Xiangling Zhu\\  University of Electronic Science and Technology of China, Zhongshan Institute, Zhongshan 528402, Guangdong, P.~R.~China}
\email{jyuzxl@163.com}
 \thanks{Corresponding author: Songxiao Li.}

\begin{abstract}
We study the Dirichlet Morrey type space $D_K^s$ on the unit disc $\mathbb{D}$. Under standard integral assumptions on $K$ and $s$, we characterize boundedness and compactness of the embeddings $\mathrm{id}\colon D_K^s\to L^2(\mu)$ and $\frac{d}{dz}\colon D_K^s\to L^2(\Phi dA)$. As applications, we characterize bounded Volterra operators $T_g$, companion operators $I_g$, multipliers $M_g$, and bounded or compact composition operators $C_\varphi$ on $D_K^s$. Compactness of $T_g$ depends on the integral
\[
J_{K,s}=\int_0^1\sqrt{K(t)}\,t^{-1-s/2}\,dt.
\]
When $J_{K,s}=\infty$, $T_g$ is compact if and only if $g\in D_K^s$ and the boundary capacities on $\{|z|>\rho\}$ tend to $0$ uniformly as $\rho\to 1^-$. When $J_{K,s}<\infty$, $T_g$ is compact if and only if $g\in D_K^s$, and the boundary capacity limit is comparable to $\operatorname{dist}^2_{D_K^s}(g,D_{K,0}^s)$.
\end{abstract}
\maketitle


\section{Introduction}\label{sec:intro} Let $\mathbb{D} = \{z \in \mathbb{C} : |z| < 1\}$ be the open unit disc, let $\mathbb{T} = \partial\mathbb{D}$  be the unit circle, and let $dA(z) = \frac{1}{\pi} dxdy$ be the normalized area measure on $\mathbb{D}$. For $s > -1$, put $dA_s(z) := (1-|z|^2)^s dA(z)$. For $s>0$, the weighted Dirichlet space $D^s$ has norm
\[
\norm{f}_{D^s}^2=|f(0)|^2+ \int_\D |f'(z)|^2(1-|z|^2)^sdA(z).
\]
As in Sun and Wulan \cite{SunWulan2021}, let $K:[0,\infty)\to[0,\infty)$ be nondecreasing, right-continuous, with $K(t)>0$ for $t>0$. The space $D_K^s$ is the set of all analytic functions $f$ on $\D$ such that
\[
\sup_{a\in\D}\frac{(1-|a|^2)^s}{K(1-|a|^2)} \norm{f\circ\varphi_a-f(a)}_{D^s}^{2}<\infty.  
\]
where $\varphi_a$ is the M\"obius transformation of $\mathbb{D}$ given by
\[
\varphi_a(z) = \frac{a-z}{1-\overline{a}z}, \qquad z \in \mathbb{D}.
\]

By a change of variables, we use the norm
\begin{equation}
\label{eq:DKs_norm_def} \norm{f}_{D_K^s}:=|f(0)|+\norm{f}_{D_{K,*}^s}<\infty, 
\end{equation}
where
\begin{equation}
\label{eq:DKs_mobius_def} \norm{f}_{D_{K,*}^s}^{2} :=\sup_{a\in\D}\frac{(1-|a|^2)^s}{K(1-|a|^2)} \int_\D |f'(z)|^2(1-|\varphi_a(z)|^2)^sdA(z). 
\end{equation}
This norm is equivalent to the square-root norm in \cite{SunWulan2021}, so they give the same space. For the results below, we impose the integral conditions from \cite{SunWulan2021}. Put
\[
\varphi_K(u)=\sup_{0<t\le1}\frac{K(ut)}{K(t)},\qquad u>0,
\]
and consider the two conditions
\begin{equation}
\label{eq:K_cond1} \int_0^1\frac{\varphi_K(u)}{u}du<\infty 
\end{equation}
and
\begin{equation}
\label{eq:K_cond2} \int_1^\infty\frac{\varphi_K(u)}{u^{1+\sigma}}du<\infty,\qquad \sigma>0. 
\end{equation}
Throughout the paper, we assume $0<\sigma<2$ and $\frac{\sigma}{2}\le s<\infty$. We need these assumptions for our results, not for the definition of $D_K^s$. Condition \eqref{eq:K_cond2} implies $K(2t)\le\varphi_K(2)K(t)$ and
\[
\frac{K(v)}{K(u)}\lesssim (v/u)^\sigma\quad (0<u\le v\le 1),\qquad \sum_{n\ge 0} 2^{-2sn}\varphi_K(2^n)<\infty,
\]
while \eqref{eq:K_cond1} implies $K(0)=0$. For a boundary arc $I\subseteq\T$, let $|I|$ denote its normalized length and put
\[
Q_I=\{re^{i\theta}\in\D : 1-|I|\le r<1,\ e^{i\theta}\in I\},\qquad Q_\T=\D.
\]
Under \eqref{eq:K_cond2} for some $0<\sigma<2$ and $\frac{\sigma}{2}\le s<\infty$, \cite[Theorem 2.2]{SunWulan2021} gives
\begin{equation}
\label{eq:DKs_box_equiv_intro} \norm{f}_{D_{K,*}^s}^2 \asymp \sup_{I\subseteq\T}\frac{1}{K(|I|)}\int_{Q_I} |f'(z)|^2 dA_s(z). 
\end{equation}
Thus $|f'|^2 dA_s$ is a $K$-Carleson measure. We write $\dot{D}_K^s = \{f\in D_K^s : f(0)=0\}$.  For fixed $K$, \eqref{eq:DKs_mobius_def} gives
\[
D_K^{s_1} \hookrightarrow D_K^{s_2}\quad (0<s_1\le s_2).
\]
Taking $a=0$ also gives $D_K^s \hookrightarrow D^s$. When $K(t)=t^p$, we get $D_K^p = Q_p$ \cite{AXZ1995,Xiao2001,Xiao2006}. For $K(t)=t^{p\lambda}$ with $0<p\le 1$ and $0<\lambda\le 1$, $D_K^p$ is the Dirichlet Morrey space $D_\lambda^p$ from \cite{GMS2019}. Setting $s=1$ gives the analytic Morrey space $H_K^2$ of Wulan and Zhou \cite{WulanZhou2013}. If $K\equiv 1$, then $D_K^s = D^s$, so \eqref{eq:K_cond1} fails.

In this paper, we consider a positive Borel measure $\mu$ and a nonnegative measurable weight $\Phi$ on $\D$, and we ask when the embeddings
\[
\id : D_K^s \longrightarrow L^2(\mu) \qquad \text{and} \qquad \frac{d}{dz} : D_K^s \longrightarrow L^2(\Phi dA)
\]
are bounded or compact. Earlier results on $K$-Carleson measures, tent spaces, and fractional derivatives for $D_K^s$ were given by Sun and Wulan \cite{SunWulan2021}; see also \cite{Sun2022}.

For Dirichlet and Besov spaces, testing single Carleson boxes is not sufficient, and capacity or tree methods are used instead \cite{ARS2002,Zhu2007}. Recently, dyadic capacity conditions were found for Bloch and $Q_p$ spaces in \cite{HuZhou2026b} and for $Q_K$ spaces in \cite{CaoJiangLi2026}. In the space $D_K^s$, the weight $K(|I|)^{-1}$ and the measure $dA_s$ act together in a tent space $T_K^s$. We express $f-f(0)$ by an integrated weighted Bergman kernel and introduce two dyadic capacities. Boundedness of $\id$ corresponds to finite capacity, while compactness corresponds to vanishing of the capacity on $\{|z|>\rho\}$ as $\rho\to 1^-$. For each dyadic level $N$, the two capacities are comparable via semidefinite duality and the complex Grothendieck inequality.

We apply the trace theorems to Volterra operators $T_g$, companion operators $I_g$, and pointwise multipliers $M_g$. For previous work on these operators on classical spaces and Dirichlet--Morrey type spaces, see \cite{Aleman1995,Aleman1997,PauZhao2014} and \cite{GMS2019,HuLiu2023,HuYangLi2021}. These three operators satisfy
\[
(T_g f)' = f g',\qquad (I_g f)' = f' g,\qquad g f = f(0)g(0) + T_g f + I_g f.
\]
To study compactness of $T_g$, we set
\begin{equation}
\label{eq:JKs_intro} J_{K,s} = \int_0^1 \sqrt{K(t)}\, t^{-1-s/2}\, dt.
\end{equation}
If $J_{K,s}=\infty$, then $T_g$ is compact if and only if $g\in D_K^s$ and the capacities on $\{|z|>\rho\}$ go to $0$ uniformly as $\rho\to 1^-$. If $J_{K,s}<\infty$, then $D_K^s \hookrightarrow H^\infty$ is already compact, so $T_g$ is compact whenever $g\in D_K^s$. For example, when $K(t)=t^{3/2}$, $s=1$, and $\sigma=7/4$, both \eqref{eq:K_cond1} and \eqref{eq:K_cond2} hold and $J_{K,1}=4$. This does not conflict with unbounded functions in $Q_K$, because the inclusion $Q_K \subseteq D_K^s$ depends on the parameters and fails in this case; see the remark after Theorem~\ref{thm:Tg_compact_convergent}. We also show that when $J_{K,s}<\infty$, the boundary capacity limit is equivalent to the squared distance from $g$ to the closure of polynomials in $D_K^s$. Thus, in this case, this vanishing capacity condition means that $g$ can be approximated by polynomials, and it is not needed for the compactness of $T_g$. The derivative embedding is used for composition operators $C_\varphi f = f\circ\varphi$. Composition operators on $\mathrm{BMOA}$, Bloch, $Q_p$, and $Q_K$ spaces are in \cite{BCM1999, Li2005, LiWulan2007, Lou2001, Smith1999, WZZ2009}. From
\[
(C_\varphi f)' = (f'\circ\varphi)\varphi'
\]
and the area formula, the norm of $C_\varphi f$ is written with weighted counting functions. We give dyadic conditions for the $L^2$ derivative embedding using $K(|I|)$ and $dA_s$, and apply them to these counting functions. This gives necessary and sufficient conditions for $C_\varphi$ to be bounded or compact on $D_K^s$. Related conditions without test functions on $Q_K$ and $Q_p$ are in \cite{HuLuoXiaoZhou2026, HuZhou2026a}. Section~\ref{sec:carleson_embedding} proves the projection estimates, dyadic approximations, and embedding theorems. Section~\ref{sec:integral_multipliers} treats Volterra operators, companion operators, multipliers, and the relation between boundary capacities and polynomial approximation. Section~\ref{sec:derivative_embeddings} proves the derivative embedding criteria; Section~\ref{sec:composition_operators} applies them to composition operators. Throughout the paper, $A \lesssim B$ means that $A \le CB$ for some constant $C>0$, and $A \asymp B$ means that $A \lesssim B \lesssim A$.

\section{The $D_K^s$--Carleson Measure and Trace Embedding Problem}\label{sec:carleson_embedding}

\subsection{Tent Spaces and Weighted Bergman Projections}
To study the trace embedding of $D_K^s$ into $L^2(\mu)$, we introduce the \emph{Morrey-type tent space} $T_K^s$.

\begin{definition}\label{def:TKs} Suppose $K$ satisfies \eqref{eq:K_cond2} for some $0<\sigma<2$ and $\frac{\sigma}{2}\le s<\infty$. The tent space $T_K^s$ consists of the Lebesgue measurable functions $F$ on $\D$ for which
\begin{equation}
\label{eq:TKs_norm} \norm{F}_{T_K^s}^2 := \sup_{I\subset\T} \frac{1}{K(|I|)} \int_{Q_I} |F(z)|^2 dA_s(z) < \infty. 
\end{equation}
\end{definition}

We have the norm equivalence
\begin{equation}
\label{eq:DKs_TKs_equiv} f\in D_K^s \quad\text{if and only if}\quad f'\in T_K^s,\quad \text{with } \norm{f}_{D_{K,*}^s} \asymp \norm{f'}_{T_K^s}. 
\end{equation}
Fix a parameter $b>\max\{s,\sigma,1\}$, where $\sigma\in(0,2)$. The weighted Bergman projection $B_b$ is defined by
\begin{equation}
\label{eq:Bb_def} B_b\psi(z) := \int_\D \psi(w)\frac{c_b}{(1-z\bar w)^{2+b}} dA_b(w),\qquad \text{where } c_b = b+1. 
\end{equation}
For $f\in D_K^s$, the inequality $b>s$ gives
\begin{align*}
 \int_\D |f'(w)|^2(1-|w|^2)^b dA(w) &\leqslant \int_\D |f'(w)|^2(1-|w|^2)^s dA(w) \\ &\lesssim \sup_{I\subseteq\T} \frac{1}{K(|I|)} \int_{Q_I} |f'(w)|^2(1-|w|^2)^s dA(w) < +\infty, 
\end{align*}
Hence $f'\in A^2(dA_b)$. The reproducing formula yields
\[
f(z)-f(0) = \int_\D f'(w)\left(\int_0^z \frac{c_b}{(1-\bar w\xi)^{2+b}} d\xi\right) dA_b(w).
\]
The integral Bergman kernel is defined by
\begin{equation}
\label{eq:LBb_def} L_{B_b}(z,w) := \int_0^z \frac{c_b d\xi}{(1-\xi\bar w)^{2+b}} = \frac{1}{\bar w}\left[\frac{1}{(1-z\bar w)^{1+b}} - 1\right],\quad z,w\in\D,\qquad L_{B_b}(z,0) = (b+1)z, 
\end{equation}
and the reduced weighted Bergman operator is
\begin{equation}
\label{eq:Bb0_def} B_{b,0}\psi(z) := \int_\D \psi(w) L_{B_b}(z,w) dA_b(w). 
\end{equation}
Note that for every $\psi\in L^1(dA_b)$, $(B_{b,0}\psi)'(z) = B_b\psi(z)$ and $B_{b,0}\psi(0)=0$.

\begin{lemma}\label{lem:Bb-bounded} Suppose $K$ satisfies \eqref{eq:K_cond2} for some $0<\sigma<2$ and $\frac{\sigma}{2}\le s<\infty$, and fix $b>\max\{s,\sigma,1\}$. Then $B_b$ is bounded on $T_K^s$: there is a constant $C>0$ such that
\begin{equation}
\label{eq:Bb_bounded} \norm{B_b G}_{T_K^s} \le C \norm{G}_{T_K^s},\qquad \forall G\in T_K^s. 
\end{equation}
\end{lemma}

\begin{proof} By homogeneity, assume $\norm{G}_{T_K^s}=1$. It suffices to prove that for every arc $J\subseteq\T$,
\begin{equation}
\label{eq:Bb_goal} \frac{1}{K(|J|)} \int_{Q_J} |B_b G(z)|^2 dA_s(z) \lesssim 1. 
\end{equation}
For each $J\subseteq\T$ and $n\ge 0$, let $J^{(n)}$ be the concentric arc of length $\min\{2^n|J|, 1\}$. We decompose $G$ as
\begin{equation}
\label{eq:G_decomp} G = G_0 + \sum_{n=2}^\infty G_n, 
\end{equation}
Whenever $J^{(n)}=\T$, we set $J^{(m)}=\T$ for all $m\ge n$. Here $G_0 = G\chi_{Q_{J^{(2)}}}$ and $G_n = G\chi_{Q_{J^{(n+1)}}\setminus Q_{J^{(n)}}}$ for $n\ge 2$. By the triangle inequality, it suffices to show:
\begin{equation}
\label{eq:Bb_G0_goal} \frac{1}{K(|J|)} \int_{Q_J} |B_b G_0(z)|^2 dA_s(z) \lesssim 1, \end{equation}
\begin{equation}
\label{eq:Bb_Gn_goal} \frac{1}{K(|J|)} \int_{Q_J} \left|\sum_{n=2}^\infty B_b G_n(z)\right|^2 dA_s(z) \lesssim 1. 
\end{equation}
\noindent\textbf{Estimate for $G_0$.} Since $b>s$, the Forelli--Rudin estimates imply that $B_b$ is bounded on $L^2(dA_s)$. Hence
\begin{align}
\label{eq:Bb_G0_est} \int_{Q_J} |B_b G_0(z)|^2 dA_s(z) &\le \int_\D |B_b G_0(z)|^2 dA_s(z) \lesssim \int_\D |G_0(z)|^2 dA_s(z) \nonumber\\ &= \int_{Q_{J^{(2)}}} |G(z)|^2 dA_s(z) \le K(|J^{(2)}|) \le \varphi_K(4) K(|J|), 
\end{align}
which proves \eqref{eq:Bb_G0_goal}.

\noindent \textbf{Estimate for $G_n$, $n\ge 2$.} For $z\in Q_J$ and $w\in Q_{J^{(n+1)}}\setminus Q_{J^{(n)}}$, Lemma 2.2 in \cite{HuZhou2026a} gives $|1-z\bar w| \gtrsim \min\{2^n|J|, 1\} \asymp|J^{(n)}|$. By the Cauchy--Schwarz inequality,
\begin{align}
\label{eq:Bb_Gn_pointwise} |B_b G_n(z)| &\lesssim \int_{Q_{J^{(n+1)}}\setminus Q_{J^{(n)}}} \frac{|G(w)|}{|1-z\bar w|^{2+b}} dA_b(w) \nonumber\\ &\lesssim \frac{1}{|J^{(n+1)}|^{2+b}} \int_{Q_{J^{(n+1)}}} |G(w)| (1-|w|^2)^{s/2}(1-|w|^2)^{b-s/2} dA(w) \nonumber\\ &\le \frac{1}{|J^{(n+1)}|^{2+b}} \left(\int_{Q_{J^{(n+1)}}} |G(w)|^2 dA_s(w)\right)^{1/2} \left(\int_{Q_{J^{(n+1)}}} (1-|w|^2)^{2b-s} dA(w)\right)^{1/2}. 
\end{align}
Since $\norm{G}_{T_K^s}=1$, $\left(\int_{Q_{J^{(n+1)}}} |G(w)|^2 dA_s(w)\right)^{1/2} \le K(|J^{(n+1)}|)^{1/2}$. Since $2b-s>0$,
\begin{equation}
\label{eq:Bb_Gn_vol} \int_{Q_{J^{(n+1)}}} (1-|w|^2)^{2b-s} dA(w) \lesssim |J^{(n+1)}| \int_0^{|J^{(n+1)}|} t^{2b-s} dt \asymp |J^{(n+1)}|^{2b-s+2}. 
\end{equation}
Therefore,
\begin{equation}
\label{eq:Bb_Gn_bound} |B_b G_n(z)| \lesssim \frac{1}{|J^{(n+1)}|^{2+b}} K(|J^{(n+1)}|)^{1/2} |J^{(n+1)}|^{\frac{2b-s+2}{2}} = \frac{K(|J^{(n+1)}|)^{1/2}}{|J^{(n+1)}|^{1+s/2}}. 
\end{equation}
Integrating over $Q_J$ with respect to $dA_s(z)$:
\begin{equation}
\label{eq:Bb_Gn_int} \int_{Q_J} |B_b G_n(z)|^2 dA_s(z) \lesssim \frac{K(|J^{(n+1)}|)}{|J^{(n+1)}|^{2+s}} A_s(Q_J) \asymp K(|J^{(n+1)}|) \left(\frac{|J|}{|J^{(n+1)}|}\right)^{2+s}. 
\end{equation}
Dividing by $K(|J|)$ and using $K(|J^{(n+1)}|)/K(|J|) \lesssim (|J^{(n+1)}|/|J|)^\sigma$ from \cite[Remark 2.1]{SunWulan2021}, we get
\begin{equation}
\label{eq:Bb_Gn_ratio} \frac{1}{K(|J|)} \int_{Q_J} |B_b G_n(z)|^2 dA_s(z) \lesssim \left(\frac{|J^{(n+1)}|}{|J|}\right)^\sigma \left(\frac{|J|}{|J^{(n+1)}|}\right)^{2+s} = \left(\frac{|J|}{|J^{(n+1)}|}\right)^{2-\sigma+s}. 
\end{equation}
Set $n_J = \lceil \log_2(1/|J|)\rceil$; then $G_n=0$ for $n\ge n_J$. Since $2-\sigma+s>0$, Minkowski's inequality gives
\begin{align}
\label{eq:Bb_Gn_mink} \left(\frac{1}{K(|J|)} \int_{Q_J} \left|\sum_{n=2}^\infty B_b G_n(z)\right|^2 dA_s(z)\right)^{1/2} &\le \sum_{n=2}^\infty \left(\frac{1}{K(|J|)} \int_{Q_J} |B_b G_n(z)|^2 dA_s(z)\right)^{1/2} \nonumber\\ &\lesssim \sum_{2\le n<n_J} \left(\frac{|J|}{|J^{(n+1)}|}\right)^{\frac{2-\sigma+s}{2}} \nonumber\\ &\lesssim \sum_{n=2}^\infty 2^{-n(2-\sigma+s)/2} \lesssim 1. 
\end{align}
This proves \eqref{eq:Bb_Gn_goal} and completes the proof of Lemma~\ref{lem:Bb-bounded}. \end{proof}

\begin{proposition}\label{prop:Bb0_surjective} Suppose $K$ satisfies \eqref{eq:K_cond2} for some $0<\sigma<2$ and $\frac{\sigma}{2}\le s<\infty$, and $b>\max\{s,\sigma,1\}$. The linear operator $B_{b,0}: T_K^s \to \dot{D}_K^s$ is bounded and surjective. Specifically:

\begin{enumerate}[\rm (a)]
\item For every $\psi\in T_K^s$, $(B_{b,0}\psi)' = B_b\psi$ and $B_{b,0}\psi(0) = 0$.
\item $\norm{B_{b,0}\psi}_{D_{K,*}^s} \asymp \norm{B_b\psi}_{T_K^s} \lesssim \norm{\psi}_{T_K^s}$.
\item For every $f\in \dot{D}_K^s$, take $\psi=f'$; then $f=B_{b,0}\psi$ and $\norm{\psi}_{T_K^s} \asymp \norm{f}_{D_{K,*}^s}$. \end{enumerate}

\end{proposition}

\begin{proof} By Lemma~\ref{lem:Bb-bounded} and $(B_{b,0}\psi)'=B_b\psi$, $\norm{B_{b,0}\psi}_{D_{K,*}^s} \asymp \norm{B_b\psi}_{T_K^s} \lesssim \norm{\psi}_{T_K^s}$, proving boundedness. For surjectivity, take $f\in \dot{D}_K^s$ and put $\psi=f'\in T_K^s$. Since $f'\in A^2(dA_b)$, $B_b f' = f'$, and integrating gives $B_{b,0}f'(z) = \int_0^z B_b f'(\xi)d\xi = \int_0^z f'(\xi)d\xi = f(z)-f(0)=f(z)$. \end{proof}

\subsection{The $b$-Admissible Polar Dyadic Resolution}
We construct the $dA_b$-weighted polar dyadic grid on $\D$. The polar coordinate map, which is one-to-one off a null set, is given by
\begin{equation}
\label{eq:polar_map} \Theta(s,t) := \sqrt{s}e^{2\pi it},\qquad (s,t)\in [0,1)\times[0,1). 
\end{equation}
Under the substitution $s=r^2$ and $t=\theta/(2\pi)$, for any measurable function $\psi$, we have
\begin{equation}
\label{eq:polar_int} \int_\D \psi(z) dA_b(z) = \int_0^1\int_0^1 \psi\left(\sqrt{s}e^{2\pi it}\right)(1-s)^b ds dt. 
\end{equation}
Thus $\Theta$ pulls $dA_b$ back to the product weighted measure on $[0,1)^2$:
\begin{equation}
\label{eq:nu_b_def} d\nu_b(s,t) := (1-s)^b ds dt. 
\end{equation}
Thus we measure the polar dyadic tiles with $A_b$ rather than with the standard area $A$. For any measurable set $R\subset\D$, let $A_b(R) := \int_R dA_b$. For $N\ge 0$ and $0\le j,k\le 2^N-1$, let
\begin{equation}
\label{eq:SNjk} S_{N,j,k} := \left[\frac{j}{2^N}, \frac{j+1}{2^N}\right)\times \left[\frac{k}{2^N}, \frac{k+1}{2^N}\right) 
\end{equation}
be the dyadic squares in $[0,1)^2$, and define the corresponding polar dyadic tiles by
\begin{equation}
\label{eq:RNjk} R_{N,j,k} := \Theta(S_{N,j,k}) = \left\{re^{i\theta} : \frac{j}{2^N} \le r^2 < \frac{j+1}{2^N},\ \frac{2\pi k}{2^N} \le \theta < \frac{2\pi(k+1)}{2^N}\right\}. 
\end{equation}
The weighted mass of each tile $R_{N,j,k}$ satisfies
\begin{equation}
\label{eq:Ab_RNjk} A_b(R_{N,j,k}) = 2^{-N}\int_{j/2^N}^{(j+1)/2^N} (1-s)^b ds \asymp 2^{-2N}\left(1-\frac{j}{2^N}\right)^b. 
\end{equation}
For the $D_K^s$--Carleson measure problem we define the $dA_b$-weighted conditional expectation
\begin{equation}
\label{eq:ENb_def} E_N^{(b)}\psi := \sum_{R\in\cR_N} \left(\frac{1}{A_b(R)}\int_R \psi dA_b\right)\mathbf{1}_R, 
\end{equation}
where $\cR_0 := \{\D\}$ and $\cR_N := \{R_{N,j,k} : 0\le j,k\le 2^N-1\}$. By the martingale convergence theorem applied to the finite weighted measure space $([0,1)^2, d\nu_b)$, we obtain
\begin{equation}
\label{eq:ENb_conv} E_N^{(b)}\psi \longrightarrow \psi \quad\text{in } L^1(dA_b),\qquad \forall \psi\in L^1(dA_b). 
\end{equation}
Thus $\cR = \{\cR_N\}_{N\ge 0}$ is a $b$-admissible dyadic resolution of $\D$:

\begin{enumerate}[\rm (a)]
\item Each $\cR_N$ is a finite Borel partition of $\D$;
\item The partitions are nested: every tile in $\cR_{N+1}$ is contained, modulo $A_b$-null sets, in a unique tile of $\cR_N$;
\item The associated $dA_b$-weighted conditional expectations $E_N^{(b)}\psi$ converge to $\psi$ in $L^1(dA_b)$ for every $\psi\in L^1(dA_b)$;
\item For each $N\ge 0$, an arbitrary ordering of the finite set $\cR_N$ is fixed once and for all. \end{enumerate}

\begin{lemma}\label{lem:tile_measure} Let $0<b<+\infty$ and $N\ge 1$. Let $R = R_{N,j,k}\in\cR_N$ be a dyadic tile.

\begin{enumerate}[\rm (1)]
\item If $R\in\cR_N^{\mathrm{bd}}$ (i.e., $j=2^N-1$), then
\begin{equation}
\label{eq:tile_bd} A_b(R) = \frac{2^{-(b+2)N}}{b+1}. 
\end{equation}
\item If $R\in\cR_N^{\mathrm{int}}$ (i.e., $0\le j\le 2^N-2$), then
\begin{equation}
\label{eq:tile_int} A_b(R) \ge \frac{2^{-(b+2)N}}{b+1}. 
\end{equation}
\end{enumerate}

Thus $A_b(R) \ge \frac{2^{-(b+2)N}}{b+1}$ holds uniformly for all $R\in\cR_N$. \end{lemma}

\begin{proof} Direct evaluation in polar coordinates gives
\[
A_b(R_{N,j,k}) = \left(\frac{1}{2\pi}\int_{\frac{2\pi k}{2^N}}^{\frac{2\pi(k+1)}{2^N}} d\theta\right) \int_{\sqrt{j 2^{-N}}}^{\sqrt{(j+1)2^{-N}}} (1-r^2)^b \cdot 2r dr = 2^{-N}\int_{j2^{-N}}^{(j+1)2^{-N}} (1-s)^b ds.
\]
For $j=2^N-1$, substituting the limits gives
\[
A_b(R_{N,2^N-1,k}) = 2^{-N}\int_{1-2^{-N}}^1 (1-s)^b ds = 2^{-N}\frac{(2^{-N})^{b+1}}{b+1} = \frac{2^{-(b+2)N}}{b+1},
\]
which proves \eqref{eq:tile_bd}. For $0\le j\le 2^N-2$ and $s\in[j2^{-N}, (j+1)2^{-N}]$, we have
\[
(1-s)^b \ge \bigl(1-(j+1)2^{-N}\bigr)^b \ge 2^{-bN}.
\]
Thus
\[
A_b(R_{N,j,k}) \ge 2^{-N}\cdot 2^{-N}\cdot 2^{-bN} = 2^{-(b+2)N} \ge \frac{2^{-(b+2)N}}{b+1},
\]
and \eqref{eq:tile_int} follows.\end{proof}

\begin{lemma}\label{lem:conditional_expectation_bounded}
Let $K$ satisfy \eqref{eq:K_cond2} with $0<\sigma<2$ and $\frac{\sigma}{2}\le s<\infty$, and fix $b>\max\{s,\sigma,1\}$. Then
\begin{equation}
\label{eq:ENb_bounded} \norm{E_N^{(b)} F}_{T_K^s} \lesssim \norm{F}_{T_K^s},\qquad F\in T_K^s,\ N\ge 0,
\end{equation}
where the implied constant is independent of $N$.
\end{lemma}

\begin{proof} When $N=0$, $E_0^{(b)}F = (b+1)\int_\D F dA_b$ is a constant. By Cauchy--Schwarz and the bound on $Q_\T=\D$,
\begin{align*}
 |E_0^{(b)}F|^2 &\le (b+1)^2 \left(\int_\D |F|^2 dA_s\right)\left(\int_\D (1-|w|^2)^{2b-s} dA(w)\right) \\ &\le \frac{(b+1)^2 K(1)}{2b-s+1}\norm{F}_{T_K^s}^2, \\ \norm{1}_{T_K^s}^2 &\lesssim \sup_{0<h\le 1}\frac{h^{s+2}}{K(h)} \lesssim \frac{1}{K(1)}\sup_{0<h\le 1} h^{s+2-\sigma} \le \frac{C}{K(1)}. 
\end{align*}
Thus $\norm{E_0^{(b)}F}_{T_K^s} \lesssim \norm{F}_{T_K^s}$. Assume now $N\ge 1$ and, by homogeneity, $\norm{F}_{T_K^s}=1$. For any arc $J\subseteq\T$, we show that
\begin{equation}
\label{eq:ENb_goal} \frac{1}{K(|J|)}\int_{Q_J} |E_N^{(b)}F(z)|^2 dA_s(z) \lesssim 1. 
\end{equation}
For each $n\ge 0$, let $J^{(n)}\subseteq\T$ denote the arc concentric with $J$ satisfying $|J^{(n)}| = \min\{2^n|J|, 1\}$. We decompose $F$ as
\begin{equation}
\label{eq:F_decomp} F = F_0 + \sum_{n=2}^\infty F_n, 
\end{equation}
Here $J^{(m)}=\T$ whenever $J^{(n)}=\T$ and $m\ge n$, $F_0 = F\chi_{Q_{J^{(2)}}}$, and $F_n = F\chi_{Q_{J^{(n+1)}}\setminus Q_{J^{(n)}}}$ ($n\ge 2$). By the triangle inequality, it suffices to prove:
\begin{equation}
\label{eq:ENb_F0_goal} \frac{1}{K(|J|)}\int_{Q_J} |E_N^{(b)}F_0(z)|^2 dA_s(z) \lesssim 1, \end{equation}
\begin{equation}
\label{eq:ENb_Fn_goal} \frac{1}{K(|J|)}\int_{Q_J} \left|\sum_{n=2}^\infty E_N^{(b)}F_n(z)\right|^2 dA_s(z) \lesssim 1. 
\end{equation}
\noindent\textbf{Estimate of \eqref{eq:ENb_F0_goal}} Because the tiles in $\cR_N$ are disjoint, the definition of the conditional expectation gives
\begin{equation}
\label{eq:ENb_F0_sum} \int_{Q_J} |E_N^{(b)}F_0(z)|^2 dA_s(z) = \sum_{R\cap Q_J\neq\emptyset} \left|\frac{1}{A_b(R)}\int_{R\cap Q_{J^{(2)}}} F(w)dA_b(w)\right|^2 A_s(R\cap Q_J). 
\end{equation}
We classify the tiles $R\in\cR_N$ into interior tiles $R\in\cR_N^{\mathrm{int}}$ and boundary tiles $R\in\cR_N^{\mathrm{bd}}$:

\begin{enumerate}[\rm (a)]
\item If $R\in\cR_N^{\mathrm{int}}$, write $R=R_{N,j,k}$ with $0\le j\le 2^N-2$. For $z,w\in R$, we have $1-|z|^2 \asymp 1-|w|^2 \asymp \frac{2^N-j}{2^N}$. Thus $dA_s(z) \asymp (1-|w|^2)^{s-b} dA_b(z)$, and $A_s(R\cap Q_J) \le A_s(R) \asymp \left(\frac{2^N-j}{2^N}\right)^{s-b} A_b(R)$. By the Cauchy--Schwarz inequality,
\begin{equation}
\label{eq:ENb_int_CS} \left|\int_{R\cap Q_{J^{(2)}}} F dA_b\right|^2 \le A_b(R) \int_{R\cap Q_{J^{(2)}}} |F(w)|^2 dA_b(w). 
\end{equation}
Hence
\begin{align}
\label{eq:ENb_int_est} \left|\frac{1}{A_b(R)}\int_{R\cap Q_{J^{(2)}}} F dA_b\right|^2 A_s(R\cap Q_J) &\le \frac{A_s(R)}{A_b(R)} \int_{R\cap Q_{J^{(2)}}} |F(w)|^2 dA_b(w) \nonumber\\ &\asymp \frac{A_s(R)\left(\frac{2^N-j}{2^N}\right)^{b-s}}{A_b(R)} \int_{R\cap Q_{J^{(2)}}} |F(w)|^2 dA_s(w) \nonumber\\ &\lesssim \int_{R\cap Q_{J^{(2)}}} |F(w)|^2 dA_s(w). 
\end{align}
\item If $R\in\cR_N^{\mathrm{bd}}$, then $j=2^N-1$, so $A_b(R)\asymp 2^{-(b+2)N}$ and $A_s(R)\asymp 2^{-(s+2)N}$. Cauchy--Schwarz gives
\begin{align}
\label{eq:ENb_bd_CS} \left|\int_{R\cap Q_{J^{(2)}}} F dA_b\right|^2 &\le \left|\int_{R\cap Q_{J^{(2)}}} |F(w)|(1-|w|^2)^{\frac{s}{2}}\cdot (1-|w|^2)^{b-\frac{s}{2}} dA(w)\right|^2 \nonumber\\ &\le \left(\int_{R\cap Q_{J^{(2)}}} |F(w)|^2(1-|w|^2)^s dA(w)\right)\cdot \left(\int_{R\cap Q_{J^{(2)}}} (1-|w|^2)^{2b-s} dA(w)\right). 
\end{align}
Since $2b-s\ge 0$, the integral satisfies
\begin{equation}
\label{eq:ENb_bd_vol} \int_{R\cap Q_{J^{(2)}}} (1-|w|^2)^{2b-s} dA(w) \le 2^{-N}\int_0^{2^{-N}} t^{2b-s} dt \asymp 2^{-(2b-s+2)N}. 
\end{equation}
Thus,
\begin{align}
\label{eq:ENb_bd_est} \left|\frac{1}{A_b(R)}\int_{R\cap Q_{J^{(2)}}} F dA_b\right|^2 A_s(R\cap Q_J) &\lesssim \frac{2^{-(2b-s+2)N}}{(2^{-(b+2)N})^2} A_s(R) \int_{R\cap Q_{J^{(2)}}} |F(w)|^2 dA_s(w) \nonumber\\ &\asymp \frac{2^{-(2b-s+2)N}\cdot 2^{-(s+2)N}}{2^{-(2b+4)N}} \int_{R\cap Q_{J^{(2)}}} |F(w)|^2 dA_s(w) \nonumber\\ &= \int_{R\cap Q_{J^{(2)}}} |F(w)|^2 dA_s(w). 
\end{align}
\end{enumerate}

Substituting estimates (a) and (b) into \eqref{eq:ENb_F0_sum} and summing over $R\in\cR_N$ gives
\begin{align*}
 \int_{Q_J} |E_N^{(b)}F_0(z)|^2 dA_s(z) &\lesssim \sum_{R\in\cR_N} \int_{R\cap Q_{J^{(2)}}} |F(w)|^2 dA_s(w) \\ &= \int_{Q_{J^{(2)}}} |F(w)|^2 dA_s(w) \le K(|J^{(2)}|) \le \varphi_K(4)K(|J|). 
\end{align*}
Dividing both sides by $K(|J|)$ proves \eqref{eq:ENb_F0_goal}.

\noindent\textbf{Estimate of \eqref{eq:ENb_Fn_goal}} Put $h=|J|$ and $\Delta=2^{-N}$. If $h\ge 1/4$, then $Q_{J^{(2)}}=\D$ and $F_n=0$ for all $n\ge 2$. Otherwise, take $n\ge 2$ with $\ell = 2^n h < 1$ so that $Q_{J^{(n+1)}}\setminus Q_{J^{(n)}}$ is nonempty. Take $z=re^{i\theta}\in R\cap Q_J$ and $w=te^{i\phi}\in R\cap(Q_{J^{(n+1)}}\setminus Q_{J^{(n)}})$ for some $R\in\cR_N$. Let $e^{i\theta_J}$ be the center of $J$ and let $d_\T$ be the angle distance on $\T$. Then
\[
r\ge 1-h > \frac{3}{4},\qquad |r^2-t^2|<\Delta,\qquad d_\T(\theta,\phi)\le 2\pi\Delta,\qquad d_\T(\theta,\theta_J)\le \pi h.
\]
Since $w\notin Q_{J^{(n)}}$, either $1-t>\ell$ or $d_\T(\phi,\theta_J)\ge \pi\ell$, up to boundary sets of area zero. In the radial case,
\[
\Delta > |r^2-t^2| = (r-t)(r+t) \ge r(\ell-h) \ge \frac{9}{16}\ell;
\]
in the angular case,
\[
2\pi\Delta \ge d_\T(\theta,\phi) \ge d_\T(\phi,\theta_J) - d_\T(\theta,\theta_J) \ge \pi(\ell-h) \ge \frac{3\pi}{4}\ell.
\]
Hence
\[
\Delta \gtrsim \ell \ge \frac{1}{2}|J^{(n+1)}|,\qquad A_b(R) \ge \frac{\Delta^{b+2}}{b+1} \gtrsim |J^{(n+1)}|^{b+2},
\]
by Lemma~\ref{lem:tile_measure}. If $R\cap(Q_{J^{(n+1)}}\setminus Q_{J^{(n)}})=\emptyset$, then $\int_R F_n dA_b=0$. By the Cauchy--Schwarz inequality,
\begin{align}
\label{eq:ENb_Fn_CS} \int_{R\cap Q_{J^{(n+1)}}} |F(w)| dA_b(w) &\le \left(\int_{Q_{J^{(n+1)}}} |F(w)|^2 dA_s(w)\right)^{\frac{1}{2}} \left(\int_{Q_{J^{(n+1)}}} (1-|w|^2)^{2b-s} dA(w)\right)^{\frac{1}{2}} \nonumber\\ &\lesssim K(|J^{(n+1)}|)^{\frac{1}{2}} \cdot |J^{(n)}|^{\frac{2b-s+2}{2}}. 
\end{align}
Therefore, for any tile $R\in\cR_N$ containing $z$, we obtain
\begin{align}
\label{eq:ENb_Fn_pt} |E_N^{(b)}F_n(z)| &= \left|\frac{1}{A_b(R)}\int_R F_n(w) dA_b(w)\right| \nonumber\\ &= \left|\frac{1}{A_b(R)}\int_{R\cap(Q_{J^{(n+1)}}\setminus Q_{J^{(n)}})} F(w) dA_b(w)\right| \nonumber\\ &\le \frac{1}{A_b(R)}\int_{R\cap Q_{J^{(n+1)}}} |F(w)| dA_b(w) \nonumber\\ &\lesssim K(|J^{(n+1)}|)^{\frac{1}{2}} \cdot |J^{(n+1)}|^{\frac{2b-s+2}{2}} \cdot \frac{1}{|J^{(n+1)}|^{b+2}} = \frac{K(|J^{(n+1)}|)^{\frac{1}{2}}}{|J^{(n+1)}|^{1+\frac{s}{2}}}. 
\end{align}
Integrating over $Q_J$ with respect to the measure $dA_s(z)$ yields
\begin{equation}
\label{eq:ENb_Fn_int} \int_{Q_J} |E_N^{(b)}F_n(z)|^2 dA_s(z) \lesssim \frac{K(|J^{(n+1)}|)}{|J^{(n+1)}|^{2+s}} A_s(Q_J) \asymp K(|J^{(n+1)}|) \left(\frac{|J|}{|J^{(n+1)}|}\right)^{2+s}. 
\end{equation}
Dividing by $K(|J|)$ and using $\frac{K(|J^{(n+1)}|)}{K(|J|)} \lesssim \left(\frac{|J^{(n+1)}|}{|J|}\right)^\sigma$ for some $\sigma\in(0,2)$ gives
\begin{align}
\label{eq:ENb_Fn_ratio} \frac{1}{K(|J|)}\int_{Q_J} |E_N^{(b)}F_n(z)|^2 dA_s(z) &\lesssim \frac{K(|J^{(n+1)}|)}{K(|J|)} \left(\frac{|J|}{|J^{(n+1)}|}\right)^{2+s} \nonumber\\ &\lesssim \left(\frac{|J^{(n+1)}|}{|J|}\right)^\sigma \left(\frac{|J|}{|J^{(n+1)}|}\right)^{2+s} = \left(\frac{|J|}{|J^{(n+1)}|}\right)^{2-\sigma+s}. 
\end{align}
Since $2-\sigma+s>0$, Minkowski's inequality, applied as in the proof of Lemma~\ref{lem:Bb-bounded}, gives
\begin{equation}
\label{eq:ENb_Fn_mink} \left(\frac{1}{K(|J|)}\int_{Q_J}\left|\sum_{n=2}^\infty E_N^{(b)}F_n(z)\right|^2 dA_s(z)\right)^{\frac{1}{2}} \lesssim 1. 
\end{equation}
This proves \eqref{eq:ENb_Fn_goal}. Combining \eqref{eq:ENb_F0_goal} and \eqref{eq:ENb_Fn_goal} completes the proof of the lemma. \end{proof}

We now define the $D_K^s$ packet matrix. Let $\cR = \{\cR_N\}_{N\ge 0}$ be the polar dyadic resolution on $\D$ defined in Section 2.2. For each tile $R\in\cR_N$, the $D_K^s$ packet is defined by
\begin{equation}
\label{eq:Psi_R_def} \Psi_R^{(b)}(z) := B_{b,0}(\chi_R)(z) = \int_R L_{B_b}(z,w) dA_b(w),\qquad z\in\D. 
\end{equation}
By \eqref{eq:LBb_def}, $\sup_{z\in\D}\int_\D |L_{B_b}(z,w)|dA_b(w) < \infty$, so $\Psi_R^{(b)}\in L^\infty(\D)$ for every $R\in\cR_N$. Given a finite positive Borel measure $\mu$, define the packet matrix at level $N$ by
\begin{equation}
\label{eq:Gamma_def} \Gamma_{\mu,N}^{(b)}(R_1,R_2) := \int_\D \overline{\Psi_{R_1}^{(b)}(z)} \Psi_{R_2}^{(b)}(z) d\mu(z),\qquad R_1,R_2\in\cR_N. 
\end{equation}
For a coefficient vector $c=\{c_R\}_{R\in\cR_N}$, we define
\[
\norm{c}_{X_{K,s,N}} := \left\|\sum_{R\in\cR_N} c_R \chi_R\right\|_{T_K^s}.
\]
Since the tiles in $\cR_N$ are disjoint, the norm can be written as
\begin{equation}
\label{eq:XKsN_norm} \norm{c}_{X_{K,s,N}}^2 = \sup_{I\subset\T} \frac{1}{K(|I|)} \sum_{R\in\cR_N} |c_R|^2 A_s(R\cap Q_I). \end{equation}

\begin{definition}\label{def:capacities_DKs} Let $\mu$ be a positive Borel measure on $\D$. The dyadic $(K,s)$-capacity for the $D_K^s$-Carleson measure problem is
\begin{equation}
\label{eq:C_cap_def} \mathfrak{C}_{K,s,\cR}^{(b)}(\mu) := \sup_{N\ge 0}\sup_{\norm{c}_{X_{K,s,N}}\le 1} \int_\D \left|\sum_{R\in\cR_N} c_R \Psi_R^{(b)}(z)\right|^2 d\mu(z). 
\end{equation}
\end{definition}

Here $\mathfrak{C}_{K,s,\cR}^{(b)}(\mu)\in[0,\infty]$ without requiring $\mu(\D)<\infty$. If $\mu(\D)<\infty$, the packet matrix \eqref{eq:Gamma_def} is defined and
\[
\mathfrak{C}_{K,s,\cR}^{(b)}(\mu) = \sup_{N\ge 0}\sup_{\norm{c}_{X_{K,s,N}}\le 1} c^*\Gamma_{\mu,N}^{(b)} c. \]

\begin{theorem}\label{thm:trace_embedding_DKs}
Let $K$ satisfy \eqref{eq:K_cond2} with $0<\sigma<2$ and $\frac{\sigma}{2}\le s<\infty$, let $\mu$ be a positive Borel measure on $\D$, and let $\cR=\{\cR_N\}_{N\ge 0}$ be the polar dyadic resolution above. Then
\begin{equation}
\label{eq:trace_ineq} \int_\D |f(z)|^2\, d\mu(z) \lesssim \norm{f}_{D_{K,*}^s}^2,\qquad f\in \dot{D}_K^s,
\end{equation}
holds if and only if
\begin{equation}
\label{eq:C_cap_finite} \mathfrak{C}_{K,s,\cR}^{(b)}(\mu) < \infty.
\end{equation}
In addition, if $C_{\dot{D}_K^s}(\mu)$ denotes the best constant in \eqref{eq:trace_ineq}, then
\begin{equation}
\label{eq:C_cap_equiv} \mathfrak{C}_{K,s,\cR}^{(b)}(\mu) \asymp C_{\dot{D}_K^s}(\mu).
\end{equation}
\end{theorem}

\begin{proof}
Assume first that $\mathfrak{C}_{K,s,\cR}^{(b)}(\mu)<\infty$. By scaling we can assume $\norm{f}_{D_{K,*}^s}\le 1$. By Proposition~\ref{prop:Bb0_surjective}, there exists $\psi\in T_K^s$ such that $f=B_{b,0}\psi$ with $\norm{\psi}_{T_K^s}\asymp \norm{f}_{D_{K,*}^s}\le 1$. Let $E_N^{(b)}$ be the weighted dyadic conditional expectation operator; by Lemma~\ref{lem:conditional_expectation_bounded}, we have
\begin{equation}
\label{eq:ENb_expansion} E_N^{(b)}\psi = \sum_{R\in\cR_N} a_R^{(N)} \mathbf{1}_R, 
\end{equation}
where
\begin{equation}
\label{eq:aN_bound} \norm{a^{(N)}}_{X_{K,s,N}} = \norm{E_N^{(b)}\psi}_{T_K^s} \lesssim \norm{\psi}_{T_K^s} \lesssim 1. 
\end{equation}
Thus, by the definition of $\mathfrak{C}_{K,s,\cR}^{(b)}(\mu)$ and homogeneity, we obtain
\begin{equation}
\label{eq:Bb0_ENb_bound} \int_\D \left|B_{b,0}(E_N^{(b)}\psi)(z)\right|^2 d\mu(z) = \int_\D \left|\sum_{R\in\cR_N} a_R^{(N)} \Psi_R^{(b)}(z)\right|^2 d\mu(z) \lesssim \mathfrak{C}_{K,s,\cR}^{(b)}(\mu). 
\end{equation}
Since $E_N^{(b)}\psi \to \psi$ in $L^1(dA_b)$ and $\sup_{w\in\D}|L_{B_b}(z,w)|<\infty$ for each fixed $z\in\D$, we have
\begin{equation}
\label{eq:Bb0_ENb_conv} B_{b,0}(E_N^{(b)}\psi)(z) \longrightarrow B_{b,0}\psi(z) = f(z). 
\end{equation}
Applying Fatou's lemma yields
\begin{equation}
\label{eq:Fatou_trace} \int_\D |f(z)|^2 d\mu(z) \le \liminf_{N\to\infty} \int_\D \left|B_{b,0}(E_N^{(b)}\psi)(z)\right|^2 d\mu(z) \lesssim \mathfrak{C}_{K,s,\cR}^{(b)}(\mu)\norm{\psi}_{T_K^s}^2 \asymp \mathfrak{C}_{K,s,\cR}^{(b)}(\mu)\norm{f}_{D_{K,*}^s}^2. 
\end{equation}
Therefore, $C_{\dot{D}_K^s}(\mu) \lesssim \mathfrak{C}_{K,s,\cR}^{(b)}(\mu)$. Conversely, assume that \eqref{eq:trace_ineq} holds. For any $N\ge 0$ and any vector $c=\{c_R\}_{R\in\cR_N}$ satisfying $\norm{c}_{X_{K,s,N}}\le 1$, set
\begin{equation}
\label{eq:psi_cN} \psi_{c,N} = \sum_{R\in\cR_N} c_R \mathbf{1}_R. 
\end{equation}
Then $\norm{\psi_{c,N}}_{T_K^s}\le 1$, and Proposition~\ref{prop:Bb0_surjective} implies that $\norm{B_{b,0}\psi_{c,N}}_{D_{K,*}^s}\lesssim 1$. Hence,
\begin{equation}
\label{eq:trace_conv_est} \int_\D \left|\sum_{R\in\cR_N} c_R \Psi_R^{(b)}(z)\right|^2 d\mu(z) = \int_\D |B_{b,0}\psi_{c,N}(z)|^2 d\mu(z) \le C_{\dot{D}_K^s}(\mu)\norm{B_{b,0}\psi_{c,N}}_{D_{K,*}^s}^2 \lesssim C_{\dot{D}_K^s}(\mu). 
\end{equation}
Taking the supremum over all $\norm{c}_{X_{K,s,N}}\le 1$ and $N\ge 0$ gives
\begin{equation}
\label{eq:C_cap_upper} \mathfrak{C}_{K,s,\cR}^{(b)}(\mu) \lesssim C_{\dot{D}_K^s}(\mu). 
\end{equation}
This completes the proof of Theorem~\ref{thm:trace_embedding_DKs}. \end{proof}

\begin{definition}\label{def:QK_capacity_D} Let $\mu$ be a finite positive Borel measure on $\D$. The dyadic $(K,s)$-capacity for this Carleson measure problem is
\begin{equation}
\label{eq:D_cap_def} \mathfrak{D}_{K,s,\cR}^{(b)}(\mu) := \sup_{N\ge 0} \inf\left\{\sum_{m=1}^M \lambda_m K(|I_m|) : M\in\N,\ \lambda_m\ge 0,\ I_m\subseteq\T,\ \Gamma_{\mu,N}^{(b)} \le \sum_{m=1}^M \lambda_m A_{I_m,N}^{(s)}\right\}, 
\end{equation}
where $A_{I,N}^{(s)} := \diag_{R\in\cR_N} A_s(R\cap Q_I)$, and the matrix inequality is taken in the complex Hermitian positive semidefinite cone $\mathcal{S}_+^{\#\cR_N}$. We use the full Hermitian matrix in the domination, not only its eigenvalues. See \cite{VandenbergheBoyd1996} for background. \end{definition}

\begin{theorem}\label{thm:capacity_equivalence_main} Suppose $K$ satisfies \eqref{eq:K_cond2} for some $0<\sigma<2$ and $\frac{\sigma}{2}\le s<\infty$, and let $\mu$ be a finite positive Borel measure. Let $\cR=\{\cR_N\}_{N\ge 0}$ be the polar dyadic resolution on $\D$ defined in Section 2.2. Then
\begin{equation}
\label{eq:CD_equiv} \mathfrak{C}_{K,s,\cR}^{(b)}(\mu) \asymp \mathfrak{D}_{K,s,\cR}^{(b)}(\mu). 
\end{equation}
\end{theorem}

\begin{proof} Fix $N\ge 0$ and introduce the localized optimization values
\begin{equation}
\label{eq:C_local_def} \mathfrak{C}_{K,s,\cR,N}^{(b)}(\mu) := \sup_{\norm{c}_{X_{K,s,N}}\le 1} c^*\Gamma_{\mu,N}^{(b)} c, 
\end{equation}
and
\begin{equation}
\label{eq:delta_local_def} \delta_{K,s,\cR,N}^{(b)}(\mu) := \inf\left\{\sum_{m=1}^M \lambda_m K(|I_m|) : M\in\N,\ \lambda_m\ge 0,\ I_m\subseteq\T,\ \Gamma_{\mu,N}^{(b)} \le \sum_{m=1}^M \lambda_m A_{I_m,N}^{(s)}\right\}. 
\end{equation}
It follows that $\mathfrak{C}_{K,s,\cR}^{(b)}(\mu) = \sup_{N\ge 0}\mathfrak{C}_{K,s,\cR,N}^{(b)}(\mu)$ and $\mathfrak{D}_{K,s,\cR}^{(b)}(\mu) = \sup_{N\ge 0}\delta_{K,s,\cR,N}^{(b)}(\mu)$. Assume the matrix domination $\Gamma_{\mu,N}^{(b)} \le \sum_{m=1}^M \lambda_m A_{I_m,N}^{(s)}$. For any vector satisfying $\norm{c}_{X_{K,s,N}}\le 1$, we have
\begin{equation}
\label{eq:weak_duality_step} c^*\Gamma_{\mu,N}^{(b)} c \le \sum_{m=1}^M \lambda_m c^* A_{I_m,N}^{(s)} c \le \sum_{m=1}^M \lambda_m K(|I_m|). 
\end{equation}
Taking $\sup_{\norm{c}_{X_{K,s,N}}\le 1}$ and the infimum over all $\Gamma_{\mu,N}^{(b)} \le \sum_{m=1}^M \lambda_m A_{I_m,N}^{(s)}$ gives
\[
\mathfrak{C}_{K,s,\cR,N}^{(b)}(\mu) \le \delta_{K,s,\cR,N}^{(b)}(\mu).
\]
Taking the supremum over $N\ge 0$ gives
\begin{equation}
\label{eq:C_le_D} \mathfrak{C}_{K,s,\cR}^{(b)}(\mu) \le \mathfrak{D}_{K,s,\cR}^{(b)}(\mu). 
\end{equation}
We now prove the reverse bound. Consider the primal problem defining $\delta_{K,s,\cR,N}^{(b)}(\mu)$ in \eqref{eq:delta_local_def}. This is a conic linear program over the complex Hermitian positive semidefinite cone $\mathcal{S}_+^{\#\cR_N}$ \cite{VandenbergheBoyd1996}. We introduce a dual matrix variable $X\in\mathcal{S}_+^{\#\cR_N}$ as the multiplier for the matrix constraint. The associated Lagrangian function $L(\lambda,X)$ is given by
\begin{align*}
 L(\lambda,X) &:= \sum_{m=1}^M \lambda_m K(|I_m|) - \Tr\left(X\left(\sum_{m=1}^M \lambda_m A_{I_m,N}^{(s)} - \Gamma_{\mu,N}^{(b)}\right)\right) \\ &= \Tr\left(\Gamma_{\mu,N}^{(b)} X\right) + \sum_{m=1}^M \lambda_m\left(K(|I_m|) - \Tr\left(A_{I_m,N}^{(s)} X\right)\right). 
\end{align*}
The infimum of $L(\lambda,X)$ over all finite nonnegative choices of $\lambda$ is finite if and only if
\begin{equation}
\label{eq:dual_constraint} \Tr\left(A_{I,N}^{(s)} X\right) \le K(|I|),\qquad I\subseteq\T,
\end{equation}
and when \eqref{eq:dual_constraint} holds, this infimum equals $\Tr(\Gamma_{\mu,N}^{(b)} X)$.

To show strong duality, set $\Gamma = \Gamma_{\mu,N}^{(b)}$, $d=\#\cR_N$, and $B_I = A_{I,N}^{(s)}/K(|I|)$ for each arc $I$ with $|I|>0$; empty arcs can be dropped. Every diagonal entry of $B_\T$ is positive. Given a finite collection $\mathcal{F}$ of arcs with $|I|>0$ and $\T\in\mathcal{F}$, define
\begin{align*}
\delta_{\mathcal{F}} &:= \inf\left\{\sum_{I\in\mathcal{F}} t_I : t_I\ge 0,\ \sum_{I\in\mathcal{F}} t_I B_I \ge \Gamma\right\}, \\
\mathcal{K}_{\mathcal{F}} &:= \left\{X\in\mathcal{S}_+^d : \Tr(B_I X)\le 1,\ I\in\mathcal{F}\right\}.
\end{align*}
Both problems are strictly feasible: choose $t_I>0$ with $t_\T$ large enough for the primal problem, and take $X=\varepsilon I_d$ with small $\varepsilon>0$ for the dual problem. By finite-dimensional semidefinite duality,
\[
\delta_{\mathcal{F}} = \max_{X\in\mathcal{K}_{\mathcal{F}}} \Tr(\Gamma X).
\]
Let $\lambda_0 = \lambda_{\min}(B_\T)>0$. For any $X\in\mathcal{K}_{\mathcal{F}}$,
\[
0 \le \Tr X \le \lambda_0^{-1}\Tr(B_\T X) \le \lambda_0^{-1}.
\]
So $\mathcal{K}_{\mathcal{F}}\subseteq\mathcal{K}_{\{\T\}}$ is compact for every $\mathcal{F}$. Writing $t_I = \lambda_I K(|I|)$ and adding $\T$ with coefficient $0$ if needed, we get
\[
\delta_{K,s,\cR,N}^{(b)}(\mu) = \inf_{\mathcal{F}} \delta_{\mathcal{F}} =: a_N < \infty.
\]
Each compact set $\mathcal{K}_{\mathcal{F}}\cap\{X : \Tr(\Gamma X)\ge a_N\}$ is nonempty, and any finite intersection of them contains the set for the union of those arc families, so it is also nonempty. Hence there exists $X_*\in\bigcap_{\mathcal{F}}\mathcal{K}_{\mathcal{F}}$ with $\Tr(\Gamma X_*)\ge a_N$. Weak duality gives the reverse inequality. Hence
\begin{equation}
\label{eq:SDP_dual} \delta_{K,s,\cR,N}^{(b)}(\mu) = \sup\left\{\Tr(\Gamma_{\mu,N}^{(b)} X) : X\in\mathcal{S}_+^{\#\cR_N},\ \Tr(A_{I,N}^{(s)} X)\le K(|I|) \text{ for all } I\subseteq\T\right\}. 
\end{equation}
Let $X$ be any dual matrix satisfying the constraints in \eqref{eq:SDP_dual}. Since $X$ is positive semidefinite, we can choose vectors $\{u_R\}_{R\in\cR_N}$ in $\C^{\#\cR_N}$ such that
\begin{equation}
\label{eq:X_gram} X(R_2,R_1) = \inn{u_{R_1}}{u_{R_2}}_{\C^{\#\cR_N}}. 
\end{equation}
We define the scalar sequence $x_R := \norm{u_R}_{\C^{\#\cR_N}}\ge 0$. Moreover,
\begin{equation}
\label{eq:Tr_AIX} \Tr\left(A_{I,N}^{(s)} X\right) = \sum_{R\in\cR_N} x_R^2 A_s(R\cap Q_I). 
\end{equation}
The dual constraint inside \eqref{eq:SDP_dual} implies that
\begin{equation}
\label{eq:x_constraint} \sum_{R\in\cR_N} x_R^2 A_s(R\cap Q_I) = \Tr\left(A_{I,N}^{(s)} X\right) \le K(|I|),\qquad \forall I\subseteq\T. 
\end{equation}
Therefore the nonnegative $x=\{x_R\}$ satisfies
\[
\norm{x}_{X_{K,s,N}} \le 1.
\]
For $x_R>0$, write $v_R := u_R/x_R$; for $x_R=0$, choose any unit vector $v_R$. Define the auxiliary matrix
\begin{equation}
\label{eq:Lambda_def} \Lambda_{\mu,N}^{(b)}(R_1,R_2) := \Gamma_{\mu,N}^{(b)}(R_1,R_2) x_{R_1} x_{R_2}. 
\end{equation}
Since $\Gamma_{\mu,N}^{(b)}\ge 0$, we have $\Lambda_{\mu,N}^{(b)}\ge 0$. Moreover,
\begin{align}
\label{eq:Tr_GammaX_expand} \Tr(\Gamma_{\mu,N}^{(b)} X) &= \sum_{R_1,R_2\in\cR_N} \Gamma_{\mu,N}^{(b)}(R_1,R_2)\inn{u_{R_1}}{u_{R_2}}_{\C^{\#\cR_N}} \nonumber\\ &= \sum_{R_1,R_2\in\cR_N} \Lambda_{\mu,N}^{(b)}(R_1,R_2)\inn{v_{R_1}}{v_{R_2}}_{\C^{\#\cR_N}}. 
\end{align}
The finite-dimensional complex Grothendieck inequality \cite{Pisier2012} gives
\begin{equation}
\label{eq:Grothendieck_step} \left|\sum_{R_1,R_2\in\cR_N} \Lambda_{\mu,N}^{(b)}(R_1,R_2)\inn{v_{R_1}}{v_{R_2}}_{\C^{\#\cR_N}}\right| \lesssim \sup_{|s_R|,|t_R|\le 1} \left|\sum_{R_1,R_2\in\cR_N} \Lambda_{\mu,N}^{(b)}(R_1,R_2) s_{R_1} t_{R_2}\right|. 
\end{equation}
We next estimate the supremum in \eqref{eq:Grothendieck_step}. Replacing $s$ by $\bar s$ yields $\sup_{|s_R|,|t_R|\le 1} |s^*\Lambda_{\mu,N}^{(b)} t|$. Since $\Lambda_{\mu,N}^{(b)}\ge 0$, Cauchy--Schwarz gives
\begin{equation}
\label{eq:Lambda_CS} \left|s^*\Lambda_{\mu,N}^{(b)} t\right| \le \left(s^*\Lambda_{\mu,N}^{(b)} s\right)^{1/2}\left(t^*\Lambda_{\mu,N}^{(b)} t\right)^{1/2} \le \sup_{|\alpha_R|\le 1} \alpha^*\Lambda_{\mu,N}^{(b)}\alpha, 
\end{equation}
for all $|s_R|,|t_R|\le 1$. For any coefficients satisfying $|\alpha_R|\le 1$, we define $c_R := x_R\alpha_R$. Since $|x_R\alpha_R|^2 \le |x_R|^2$ whenever $|\alpha_R|\le 1$, the norm constraint $\norm{x}_{X_{K,s,N}}\le 1$ implies that $\norm{c}_{X_{K,s,N}}\le 1$. Expanding this expression gives
\begin{align}
\label{eq:alpha_Lambda_alpha} \alpha^*\Lambda_{\mu,N}^{(b)}\alpha &= \sum_{R_1,R_2\in\cR_N} \Lambda_{\mu,N}^{(b)}(R_1,R_2)\bar\alpha_{R_1}\alpha_{R_2} \nonumber\\ &= \sum_{R_1,R_2\in\cR_N} \Gamma_{\mu,N}^{(b)}(R_1,R_2) x_{R_1} x_{R_2}\bar\alpha_{R_1}\alpha_{R_2} \nonumber\\ &= c^*\Gamma_{\mu,N}^{(b)} c \le \mathfrak{C}_{K,s,\cR,N}^{(b)}(\mu). 
\end{align}
Combining the estimates \eqref{eq:Tr_GammaX_expand}--\eqref{eq:alpha_Lambda_alpha} gives
\begin{equation}
\label{eq:Tr_GammaX_bound} \Tr(\Gamma_{\mu,N}^{(b)} X) \lesssim \mathfrak{C}_{K,s,\cR,N}^{(b)}(\mu). 
\end{equation}
Taking the supremum over the dual variables in \eqref{eq:SDP_dual} gives
\[
\delta_{K,s,\cR,N}^{(b)}(\mu) \lesssim \mathfrak{C}_{K,s,\cR,N}^{(b)}(\mu).
\]
The comparison constant is independent of $N$ and $\mu$: only the universal complex Grothendieck constant enters this last comparison. The compactness bound involving $\lambda_0$ above is used at fixed $N$ and need not be uniform in $N$. Taking the supremum over $N\ge 0$ completes the proof. \end{proof}

\begin{theorem}\label{thm:boundedness_final_summary} Suppose $K$ satisfies \eqref{eq:K_cond2} for some $0<\sigma<2$ and $\frac{\sigma}{2}\le s<\infty$, and let $\mu$ be a positive Borel measure on $\D$. Then $\id : D_K^s \longrightarrow L^2(\mu)$ is bounded if and only if
\begin{equation}
\label{eq:bounded_summary} \mu(\D) + \mathfrak{D}_{K,s,\cR}^{(b)}(\mu) < +\infty. 
\end{equation}
\end{theorem}

We omit the proof of the following standard lemma.

\begin{lemma}\label{lem:compactness_criterion_DKs} The embedding operator $\id : \dot{D}_K^s \to L^2(\mu)$ is compact if and only if whenever $\{f_n\}$ is a bounded sequence in $\dot{D}_K^s$ that converges to $0$ uniformly on compact subsets of $\D$, one has $\norm{f_n}_{L^2(\mu)}\to 0$ as $n\to\infty$. \end{lemma}

\begin{theorem}\label{thm:trace_compactness_DKs} Suppose $K$ satisfies \eqref{eq:K_cond2} for some $0<\sigma<2$ and $\frac{\sigma}{2}\le s<\infty$, let $\mu$ be a finite positive Borel measure on $\D$, and let $\cR=\{\cR_N\}_{N\ge 0}$ be the polar dyadic resolution defined above. Then $\id : \dot{D}_K^s \longrightarrow L^2(\mu)$ is compact if and only if
\begin{equation}
\label{eq:compact_cond} \mathfrak{C}_{K,s,\cR}^{(b)}(\mu) < +\infty \quad\text{and}\quad \lim_{\rho\to 1^-} \mathfrak{C}_{K,s,\cR}^{(b)}(\mathbf{1}_{S_\rho}\mu) = 0, 
\end{equation}
where $S_\rho = \{z\in\D : |z|>\rho\}$. \end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:trace_compactness_DKs}] Assume that $\id$ is compact. Then the embedding is bounded, and hence, by Theorem~\ref{thm:trace_embedding_DKs},
\begin{equation}
\label{eq:compact_nec_1} \mathfrak{C}_{K,s,\cR}^{(b)}(\mu) < +\infty. 
\end{equation}
We show that
\begin{equation}
\label{eq:compact_nec_2} \lim_{\rho\to 1^-} \mathfrak{C}_{K,s,\cR}^{(b)}(\mathbf{1}_{S_\rho}\mu) = 0. 
\end{equation}
By Theorem~\ref{thm:trace_embedding_DKs}, this is equivalent to proving that $C_{\dot{D}_K^s}(\mathbf{1}_{S_\rho}\mu)\to 0$ as $\rho\to 1^-$. Suppose \eqref{eq:compact_nec_2} fails. Then there exist $\epsilon_0>0$, $\rho_n\to 1^-$ and functions $f_n\in\dot{D}_K^s$ such that
\begin{equation}
\label{eq:compact_contra} \norm{f_n}_{D_{K,*}^s}\le 1,\qquad \text{and}\quad \int_{S_{\rho_n}} |f_n(z)|^2 d\mu(z) \ge \epsilon_0. 
\end{equation}
Since the unit ball is locally bounded and closed under locally uniform limits, by Montel's theorem, we can assume $f_n$ converges uniformly on compact subsets of $\D$ to some $f\in\dot{D}_K^s$. By compactness, we have
\begin{equation}
\label{eq:compact_L2_conv} \norm{f_n - f}_{L^2(\mu)} \longrightarrow 0 \qquad (n\to\infty). 
\end{equation}
By Minkowski's inequality,
\begin{equation}
\label{eq:compact_mink} \left(\int_{S_{\rho_n}} |f_n(z)|^2 d\mu(z)\right)^{\frac{1}{2}} \le \norm{f_n - f}_{L^2(\mu)} + \left(\int_{S_{\rho_n}} |f(z)|^2 d\mu(z)\right)^{\frac{1}{2}}. 
\end{equation}
By boundedness of the embedding, $f\in L^2(\mu)$; moreover, $\mathbf{1}_{S_{\rho_n}}\to 0$ pointwise as $n\to\infty$. By the dominated convergence theorem, $\int_{S_{\rho_n}} |f(z)|^2 d\mu(z)\to 0$ as $n\to\infty$. Hence
\begin{equation}
\label{eq:compact_limsup} \limsup_{n\to\infty}\left(\int_{S_{\rho_n}} |f_n(z)|^2 d\mu(z)\right)^{\frac{1}{2}} = 0, 
\end{equation}
which contradicts the positive lower bound $\ge \sqrt{\epsilon_0}>0$ in \eqref{eq:compact_contra}. Thus \eqref{eq:compact_nec_2} holds. Conversely, assume that for this resolution,
\begin{equation}
\label{eq:compact_suff_hyp} \mathfrak{C}_{K,s,\cR}^{(b)}(\mu) < +\infty \quad\text{and}\quad \lim_{\rho\to 1^-} \mathfrak{C}_{K,s,\cR}^{(b)}(\mathbf{1}_{S_\rho}\mu) = 0. 
\end{equation}
By Theorem~\ref{thm:trace_embedding_DKs}, $\id : \dot{D}_K^s \to L^2(\mu)$ is bounded. Let $\{f_n\}$ be a bounded sequence in $\dot{D}_K^s$ that converges to $0$ uniformly on compact subsets of $\D$. We show that $\norm{f_n}_{L^2(\mu)}\to 0$. Let
\begin{equation}
\label{eq:compact_M} M = \sup_{n\ge 1}\norm{f_n}_{D_{K,*}^s} < \infty. 
\end{equation}
Given $\epsilon>0$, choose $\rho_0\in(0,1)$ close enough to $1$ that
\begin{equation}
\label{eq:compact_rho0} \mathfrak{C}_{K,s,\cR}^{(b)}(\mathbf{1}_{S_{\rho_0}}\mu) M^2 < \epsilon. 
\end{equation}
Applying Theorem~\ref{thm:trace_embedding_DKs} to the restricted measure $\mathbf{1}_{S_{\rho_0}}\mu$, we have
\begin{equation}
\label{eq:compact_outer} \int_{S_{\rho_0}} |f_n(z)|^2 d\mu(z) \lesssim \mathfrak{C}_{K,s,\cR}^{(b)}(\mathbf{1}_{S_{\rho_0}}\mu) \norm{f_n}_{D_{K,*}^s}^2 \le \epsilon, \qquad n\ge 1.
\end{equation}
Since $f_n\to 0$ uniformly on $\{|z|\le\rho_0\}$ and $\mu(\D)<\infty$,
\begin{equation}
\label{eq:compact_inner} \int_{\{|z|\le\rho_0\}} |f_n(z)|^2 d\mu(z) \longrightarrow 0. 
\end{equation}
Therefore,
\begin{equation}
\label{eq:compact_total} \limsup_{n\to\infty} \int_\D |f_n(z)|^2 d\mu(z) \lesssim \epsilon. 
\end{equation}
Since $\epsilon>0$ is arbitrary, we obtain $\norm{f_n}_{L^2(\mu)}\to 0$. By Lemma~\ref{lem:compactness_criterion_DKs}, $\dot{D}_K^s \to L^2(\mu)$ is compact. \end{proof}

Since $\mu(\D)<\infty$, the operator $f\mapsto f(0)\mathbf{1}$ from $D_K^s$ into $L^2(\mu)$ has finite rank. The decomposition $f = f(0) + (f - f(0))$ therefore shows that Theorem~\ref{thm:trace_compactness_DKs} also holds for the embedding $D_K^s \to L^2(\mu)$. By Theorem~\ref{thm:capacity_equivalence_main}, the same conditions may be written with $\mathfrak{D}_{K,s,\cR}^{(b)}$ in place of $\mathfrak{C}_{K,s,\cR}^{(b)}$.

\section{Volterra Integral Operators, Companions, and Multipliers on $D_K^s$}\label{sec:integral_multipliers} For an analytic symbol $g\in\mathcal{H}(\D)$, we define the Volterra operator $T_g$, the companion operator $I_g$, and the multiplication operator $M_g$ by
\begin{align}
 T_g f(z) &:= \int_0^z f(\zeta)g'(\zeta) d\zeta, \label{eq:Tg_def}\\ I_g f(z) &:= \int_0^z f'(\zeta)g(\zeta) d\zeta, \label{eq:Ig_def}\\ M_g f(z) &:= g(z)f(z) = f(0)g(0) + T_g f(z) + I_g f(z). \label{eq:Mg_def} 
\end{align}
For $T_g f$, $(T_g f)'(z) = f(z)g'(z)$ and $T_g f(0) = 0$. Using
\[
1 - |\varphi_a(z)|^2 = \frac{(1-|a|^2)(1-|z|^2)}{|1-\bar a z|^2},
\]
we obtain
\begin{align}
\label{eq:Tg_norm_measure} \norm{T_g f}_{D_{K,*}^s}^2 &= \sup_{a\in\D}\frac{(1-|a|^2)^s}{K(1-|a|^2)} \int_\D |f(z)|^2 |g'(z)|^2 (1-|\varphi_a(z)|^2)^s dA(z) \nonumber\\ &= \sup_{a\in\D} \int_\D |f(z)|^2 \left[|g'(z)|^2 \frac{(1-|a|^2)^{2s}(1-|z|^2)^s}{K(1-|a|^2)|1-\bar a z|^{2s}}\right] dA(z) \nonumber\\ &\triangleq \sup_{a\in\D} \int_\D |f(z)|^2 d\mu_{g,a,K,s}(z), 
\end{align}
where the positive Borel measure is
\begin{equation}
\label{eq:mu_gaKs_def} d\mu_{g,a,K,s}(z) := |g'(z)|^2 \frac{(1-|a|^2)^{2s}(1-|z|^2)^s}{K(1-|a|^2)|1-\bar a z|^{2s}} dA(z). 
\end{equation}
\subsection{Boundedness of the Volterra Operator $T_g$}
\begin{theorem}\label{thm:Tg_bounded_DKs} Suppose $K$ satisfies \eqref{eq:K_cond2} for some $0<\sigma<2$ and $\frac{\sigma}{2}\le s<\infty$, and let $g\in\mathcal{H}(\D)$. Then $T_g : D_K^s \to D_K^s$ is bounded if and only if
\begin{equation}
\label{eq:Tg_bounded_cond} g\in D_K^s \quad\text{and}\quad \sup_{a\in\D} \mathfrak{D}_{K,s,\cR}^{(b)}(\mu_{g,a,K,s}) < \infty. 
\end{equation}
\end{theorem}

\begin{proof} For any $f\in D_K^s$, decompose $f(z) = f(0) + f_0(z)$ with $f_0\in \dot{D}_K^s$. Then
\begin{equation}
\label{eq:Tg_decomp} T_g f(z) = \int_0^z \bigl(f(0)+f_0(\zeta)\bigr)g'(\zeta)\, d\zeta = f(0)\bigl(g(z)-g(0)\bigr) + T_g f_0(z).
\end{equation}
Since $|u+v|^2 \le 2|u|^2 + 2|v|^2$, it follows from \eqref{eq:Tg_norm_measure} that
\begin{align}
\label{eq:Tg_split_est} \norm{T_g f}_{D_{K,*}^s}^2 &= \sup_{a\in\D}\norm{f(0)+f_0}_{L^2(\mu_{g,a,K,s})}^2 \nonumber\\
&\le 2|f(0)|^2 \sup_{a\in\D}\mu_{g,a,K,s}(\D) + 2\sup_{a\in\D}\int_\D |f_0(z)|^2\, d\mu_{g,a,K,s}(z).
\end{align}
Taking $f(z)\equiv 1$, since $T_g 1(z) = g(z)-g(0)$, we have
\begin{equation}
\label{eq:Tg_1_norm} \sup_{a\in\D}\mu_{g,a,K,s}(\D) = \sup_{a\in\D}\int_\D 1^2 d\mu_{g,a,K,s}(z) = \norm{T_g 1}_{D_{K,*}^s}^2 = \norm{g}_{D_{K,*}^s}^2. 
\end{equation}
Thus boundedness of $T_g$ requires $g\in D_K^s$. Assume condition \eqref{eq:Tg_bounded_cond} holds, and denote
\[
M := \sup_{a\in\D}\mathfrak{D}_{K,s,\cR}^{(b)}(\mu_{g,a,K,s}) < \infty.
\]
Theorems~\ref{thm:trace_embedding_DKs} and \ref{thm:capacity_equivalence_main} give, for each fixed $a\in\D$,
\begin{equation}
\label{eq:Tg_f0_fixed_a} \int_\D |f_0(z)|^2 d\mu_{g,a,K,s}(z) \le C_0 \mathfrak{D}_{K,s,\cR}^{(b)}(\mu_{g,a,K,s})\norm{f_0}_{D_{K,*}^s}^2 \le C_0 M \norm{f_0}_{D_{K,*}^s}^2. 
\end{equation}
Taking the supremum over $a\in\D$:
\begin{equation}
\label{eq:Tg_f0_sup_a} \sup_{a\in\D}\int_\D |f_0(z)|^2 d\mu_{g,a,K,s}(z) \le C_0 M \norm{f_0}_{D_{K,*}^s}^2. 
\end{equation}
Using \eqref{eq:Tg_1_norm} and \eqref{eq:Tg_f0_sup_a} in \eqref{eq:Tg_split_est}, we obtain
\begin{equation}
\label{eq:Tg_final_bound} \norm{T_g f}_{D_{K,*}^s}^2 \le 2|f(0)|^2\norm{g}_{D_{K,*}^s}^2 + 2C_0 M\norm{f_0}_{D_{K,*}^s}^2 \le 2\left(\norm{g}_{D_{K,*}^s}^2 + C_0 M\right)\norm{f}_{D_K^s}^2.
\end{equation}
Because $T_g f(0)=0$, we have $\norm{T_g f}_{D_K^s} = \norm{T_g f}_{D_{K,*}^s} \lesssim \norm{f}_{D_K^s}$, so $T_g$ is bounded.

Conversely, suppose $T_g$ is bounded on $D_K^s$. Testing on $f\equiv 1$ gives
\[
\norm{g}_{D_{K,*}^s}^2 = \norm{T_g 1}_{D_{K,*}^s}^2 \le \norm{T_g}^2 < \infty.
\]
Hence $g\in D_K^s$. Moreover, for any $f_0\in \dot{D}_K^s$ and $a\in\D$:
\begin{equation}
\label{eq:Tg_nec_est} \int_\D |f_0(z)|^2 d\mu_{g,a,K,s}(z) \le \sup_{w\in\D}\int_\D |f_0(z)|^2 d\mu_{g,w,K,s}(z) = \norm{T_g f_0}_{D_{K,*}^s}^2 \le \norm{T_g}^2 \norm{f_0}_{D_{K,*}^s}^2. 
\end{equation}
So
\[
\mathfrak{D}_{K,s,\cR}^{(b)}(\mu_{g,a,K,s}) \le C_1 \norm{T_g}^2.
\]
Taking the supremum over $a\in\D$ gives
\[
\sup_{a\in\D}\mathfrak{D}_{K,s,\cR}^{(b)}(\mu_{g,a,K,s}) < \infty. \qedhere
\]
\end{proof}

\subsection{Compactness of the Volterra operator I: the divergent case}
We keep the same assumptions on $K,s,b$ and write
\begin{equation}
\label{eq:JKs_Srho_mua} J_{K,s} := \int_0^1 \frac{\sqrt{K(t)}}{t^{1+s/2}} dt,\qquad S_\rho := \{z\in\D : |z|>\rho\},\qquad \mu_a := \mu_{g,a,K,s}. 
\end{equation}
Every weight in this paper falls into either $J_{K,s}=\infty$ or $J_{K,s}<\infty$. The capacities below are exactly those in Definitions~\ref{def:capacities_DKs} and \ref{def:QK_capacity_D}; their input indices are not restricted.

\begin{lemma}\label{lem:scale_sum_tests} Suppose $K$ satisfies \eqref{eq:K_cond1} and \eqref{eq:K_cond2} for some $0<\sigma<2$ and $\frac{\sigma}{2}\le s<\infty$. Set $\delta_j = 2^{-j}$, $r_j = 1-\delta_j$, $\tau_j = 1-r_j^2$, $\gamma = 3s/2$, and
\[
p_j = \frac{\sqrt{K(\delta_j)}}{\delta_j^{s/2}},\qquad k_w(z) = \frac{(1-|w|^2)^s\sqrt{K(1-|w|^2)}}{(1-\overline{w}z)^{3s/2}}.
\]
There exist $j_0\ge 1$ and $c_s>0$ such that, for $\zeta\in\T$ and $N\ge j_0$, the functions
\begin{equation}
\label{eq:FNzeta_def} F_{N,\zeta}(z) := \sum_{j=j_0}^N \left(k_{r_j\zeta}(z) - k_{r_j\zeta}(0)\right) 
\end{equation}
satisfy
\begin{equation}
\label{eq:FNzeta_est} \sup_{N,\zeta}\norm{F_{N,\zeta}}_{D_K^s} < \infty,\qquad \inf_{z\in Q_I} |F_{N,\zeta}(z)| \gtrsim \sum_{j=j_0}^N p_j \quad \left(|I|\le c_s 2^{-N}\right), 
\end{equation}
where $I$ is centered at $\zeta$. Moreover, $J_{K,s}=\infty$ if and only if $\sum_{j\ge j_0} p_j = \infty$. \end{lemma}

\begin{proof} The functions $k_w$ are standard test functions for $D_K^s$ \cite[Lemma 3.1]{SunWulan2021}. Write $d = |1-\overline{\zeta}z|$. Since $r_j\ge 1/2$ and $\operatorname{Re}(1-\overline{\zeta}z)>0$,
\begin{gather*}
 \delta_j \le \tau_j = \delta_j(2-\delta_j) \le 2\delta_j,\qquad K(\delta_j) \le K(\tau_j) \le C_K K(\delta_j), \\ |1-r_j\overline{\zeta}z|^2 = \delta_j^2 + 2\delta_j r_j\operatorname{Re}(1-\overline{\zeta}z) + r_j^2 d^2 \ge \delta_j^2 + \tfrac{1}{4}d^2 \ge \tfrac{1}{8}(\delta_j+d)^2,\qquad |1-r_j\overline{\zeta}z| \le \delta_j+d. 
\end{gather*}
Hence, with $\gamma=3s/2$,
\[
|F'_{N,\zeta}(z)| = \left|\gamma\sum_{j=j_0}^N \frac{r_j\overline{\zeta}\tau_j^s\sqrt{K(\tau_j)}}{(1-r_j\overline{\zeta}z)^{\gamma+1}}\right| \lesssim \sum_{j\ge j_0} \frac{\sqrt{K(\delta_j)}\delta_j^s}{(\delta_j+d)^{1+3s/2}}.
\]
Put $\alpha = (s+2-\sigma)/2 > 0$. For $0<d\le 1$, we split the sum into two parts according to $\delta_j\ge d$ and $\delta_j<d$:
\begin{align*}
 |F'_{N,\zeta}(z)| &\lesssim \sum_{\delta_j\ge d} \frac{\sqrt{K(\delta_j)}\delta_j^s}{(\delta_j+d)^{1+3s/2}} + \sum_{\delta_j<d} \frac{\sqrt{K(\delta_j)}\delta_j^s}{(\delta_j+d)^{1+3s/2}} \\ &=: S_1 + S_2. 
\end{align*}
For $\delta_j\ge d$, the inequalities $\delta_j+d\ge \delta_j$ and $K(\delta_j)/K(d)\lesssim (\delta_j/d)^\sigma$ give
\begin{align*}
 S_1 &\le \sum_{\delta_j\ge d} \sqrt{K(\delta_j)}\delta_j^{-1-s/2} \lesssim \sqrt{K(d)} d^{-\sigma/2} \sum_{\delta_j\ge d} \delta_j^{-\alpha} \\ &\le \frac{\sqrt{K(d)}d^{-\sigma/2-\alpha}}{1-2^{-\alpha}} = \frac{\sqrt{K(d)}}{(1-2^{-\alpha})d^{1+s/2}}, 
\end{align*}
where $\sum_{\delta_j\ge d}=0$ if $\{j\ge j_0 : \delta_j\ge d\}=\emptyset$. For $\delta_j<d$, since $\delta_j+d\ge d$ and $K(\delta_j)\le K(d)$, we have
\[
S_2 \le d^{-1-3s/2}\sum_{\delta_j<d} \sqrt{K(\delta_j)}\delta_j^s \le \sqrt{K(d)} d^{-1-3s/2} \frac{d^s}{1-2^{-s}} = \frac{\sqrt{K(d)}}{(1-2^{-s})d^{1+s/2}}.
\]
Combining the bounds for $S_1$ and $S_2$ gives $|F'_{N,\zeta}(z)| \lesssim \sqrt{K(d)} d^{-1-s/2}$ for $0<d\le 1$. For $d>1$,
\[
|F'_{N,\zeta}(z)| \lesssim \sqrt{K(1)}\sum_{j\ge j_0} 2^{-js} = \sqrt{K(1)}\frac{2^{-j_0 s}}{1-2^{-s}}.
\]
So, with a constant not depending on $N$ and $\zeta$,
\[
|F'_{N,\zeta}(z)|^2 \lesssim \begin{cases} K(d) d^{-s-2}, & 0<d\le 1, \\ K(1), & d>1. \end{cases}
\]
Put $h=|I|$. Because $dA$ is normalized area measure,
\[
A_s(Q_I) = 2h\int_{1-h}^1 (1-r^2)^s r dr = \frac{h}{s+1}(2h-h^2)^{s+1} \le \frac{2^{s+1}}{s+1} h^{s+2}.
\]
When $d<h$, we have $1-|z|^2 \le 2(1-|z|) \le 2d$. Using polar coordinates centered at $\zeta$, we get
\begin{align*}
 \int_{Q_I\cap\{d<h\}} |F'_{N,\zeta}|^2 dA_s &\lesssim \int_{\D\cap\{|z-\zeta|<h\}} \frac{K(|z-\zeta|)}{|z-\zeta|^2} dA(z) \\ &\le 2\int_0^h \frac{K(t)}{t} dt = 2\int_0^1 \frac{K(hu)}{u} du \le 2K(h)\int_0^1 \frac{\varphi_K(u)}{u} du. 
\end{align*}
For $k\ge 0$ with $2^k h < 1$, set $E_k = Q_I\cap\{2^k h \le d < \min(2^{k+1}h, 1)\}$. Then
\begin{align*}
 \int_{E_k} |F'_{N,\zeta}|^2 dA_s &\lesssim \frac{K(\min\{2^{k+1}h, 1\})}{(2^k h)^{s+2}} A_s(Q_I) \\ &\lesssim K(h) 2^{-k(s+2)} \frac{K(\min\{2^{k+1}h, 1\})}{K(h)} \\ &\lesssim K(h) 2^{-k(s+2)} 2^{(k+1)\sigma} \lesssim K(h) 2^{-k(s+2-\sigma)}. 
\end{align*}
Also,
\[
\int_{Q_I\cap\{d\ge 1\}} |F'_{N,\zeta}|^2 dA_s \lesssim K(1) h^{s+2} \lesssim K(h) h^{s+2-\sigma} \le K(h).
\]
Combining the three regions gives
\begin{align}
\label{eq:FNzeta_box} \int_{Q_I} |F'_{N,\zeta}|^2 dA_s &\lesssim \int_0^h \frac{K(t)}{t} dt + h^{s+2}\sum_{\substack{k\ge 0\\ 2^k h<1}} \frac{K(\min\{2^{k+1}h, 1\})}{(2^k h)^{s+2}} + K(1)h^{s+2} \nonumber\\ &\lesssim K(h)\left(\int_0^1 \frac{\varphi_K(u)}{u} du + \frac{1}{1-2^{-(s+2-\sigma)}} + 1\right) \lesssim K(h). 
\end{align}
Since $F_{N,\zeta}(0)=0$, this proves the first estimate in \eqref{eq:FNzeta_est}. For the second estimate in \eqref{eq:FNzeta_est}, choose $j_0\ge 1$ with $2^{-j_0\gamma}\le 1/4$, and set
\[
\epsilon_\gamma = \min\left\{\frac{1}{2}, \frac{1}{2^{\gamma+3}\gamma}\right\},\qquad c_s = \frac{\epsilon_\gamma}{1+\pi}.
\]
For $|w|\le\epsilon_\gamma$, the analytic branch on the right half-plane satisfies
\begin{gather*}
 (1+w)^{-\gamma} - 1 = -\gamma w\int_0^1 (1+tw)^{-\gamma-1} dt, \\ |(1+w)^{-\gamma} - 1| \le \gamma|w|(1-|w|)^{-\gamma-1} \le \gamma 2^{\gamma+1}\epsilon_\gamma \le \frac{1}{4}, \\ \operatorname{Re}(1+w)^{-\gamma} \ge 1 - |(1+w)^{-\gamma}-1| \ge \frac{3}{4}. 
\end{gather*}
If $I$ has center $\zeta$ and $z = r\zeta e^{i\theta}\in Q_I$, then $1-r\le h$ and $|\theta|\le\pi h$, so
\[
|1-\overline{\zeta}z| \le (1-r) + r|1-e^{i\theta}| \le h + |\theta| \le (1+\pi)h.
\]
When $h\le c_s\delta_N$ and $j_0\le j\le N$, we get
\[
\left|\frac{r_j(1-\overline{\zeta}z)}{\delta_j}\right| \le (1+\pi)c_s\frac{\delta_N}{\delta_j} \le \epsilon_\gamma.
\]
Hence
\begin{align*}
 \operatorname{Re}\left(k_{r_j\zeta}(z) - k_{r_j\zeta}(0)\right) &= \tau_j^s\sqrt{K(\tau_j)}\delta_j^{-\gamma}\left[\operatorname{Re}\left(1+\frac{r_j(1-\overline{\zeta}z)}{\delta_j}\right)^{-\gamma} - \delta_j^\gamma\right] \\ &\ge \frac{1}{2}\tau_j^s\sqrt{K(\tau_j)}\delta_j^{-\gamma} \ge \frac{1}{2}\delta_j^{s-\gamma}\sqrt{K(\delta_j)} = \frac{1}{2} p_j, \\ |F_{N,\zeta}(z)| &\ge \operatorname{Re} F_{N,\zeta}(z) \ge \frac{1}{2}\sum_{j=j_0}^N p_j. 
\end{align*}
Finally, with $c'_s = 2(2^{s/2}-1)/s > 0$, doubling gives
\begin{align*}
 c'_s C_K^{-1/2} p_j &\le \sqrt{K(\delta_{j+1})}\int_{\delta_{j+1}}^{\delta_j} t^{-1-s/2} dt \\ &\le \int_{\delta_{j+1}}^{\delta_j} \frac{\sqrt{K(t)}}{t^{1+s/2}} dt \le \sqrt{K(\delta_j)}\int_{\delta_{j+1}}^{\delta_j} t^{-1-s/2} dt = c'_s p_j. 
\end{align*}
Since the integral over $[\delta_{j_0},1]$ is finite, summation proves $J_{K,s}=\infty$ if and only if $\sum_{j\ge j_0} p_j = \infty$. \end{proof}

\begin{theorem}\label{thm:Tg_compact_DKs_refined} Suppose $K$ satisfies \eqref{eq:K_cond1} and \eqref{eq:K_cond2} for some $0<\sigma<2$ and $\frac{\sigma}{2}\le s<\infty$, $J_{K,s}=\infty$, and $g\in\Hol(\D)$. Then $T_g : D_K^s \to D_K^s$ is compact if and only if
\begin{equation}
\label{eq:Tg_compact_cond} g\in D_K^s,\qquad \lim_{\rho\rightarrow 1}\sup_{a\in\D} \mathfrak{C}_{K,s,\cR}^{(b)}\left(\mathbf{1}_{S_\rho}\mu_{g,a,K,s}\right) = 0. 
\end{equation}
We can also replace $\mathfrak{C}_{K,s,\cR}^{(b)}$ by $\mathfrak{D}_{K,s,\cR}^{(b)}$. \end{theorem}

\begin{proof} Suppose $T_g$ is compact. Then $T_g$ is bounded, and $T_g 1 = g-g(0)$ gives $g\in D_K^s$. Set $d\nu_g = |g'|^2 dA_s$. For an arc $I$ centered at $\zeta$ with small length $h=|I|$, take
\[
N(h) = \left\lfloor \log_2 \frac{c_s}{h}\right\rfloor,\qquad L(h) = \sum_{j=j_0}^{N(h)} p_j.
\]
Then $h\le c_s 2^{-N(h)}$ and $L(h)\to\infty$ as $h\rightarrow 0$. Put $a_I = (1-h)\zeta$. On $Q_I$ we have $d\mu_{a_I}/d\nu_g \asymp K(h)^{-1}$. By Lemma~\ref{lem:scale_sum_tests} and \eqref{eq:Tg_norm_measure},
\begin{equation}
\label{eq:Tg_comp_vanish_box} L(h)^2\frac{\nu_g(Q_I)}{K(h)} \lesssim \int_{Q_I} |F_{N(h),\zeta}|^2 d\mu_{a_I} \le \norm{T_g F_{N(h),\zeta}}_{D_K^s}^2 \lesssim \norm{T_g}^2. 
\end{equation}
So
\[
\varepsilon_g(\eta) := \sup_{0<|I|\le\eta} \frac{\nu_g(Q_I)}{K(|I|)} \longrightarrow 0 \qquad (\eta\rightarrow 0).
\]
For a positive measure $\lambda$ on $\D$, put
\[
M_\lambda = \sup_I \frac{\lambda(Q_I)}{K(|I|)},\qquad H_a(z) = \frac{(1-|a|^2)^{2s}}{K(1-|a|^2)|1-\overline{a}z|^{2s}}.
\]
We claim that
\begin{equation}
\label{eq:Ha_lambda_est} \sup_{a\in\D}\int_\D H_a(z)\, d\lambda(z) \lesssim \left(\sum_{j=0}^\infty 2^{-2sj}\varphi_K(2^j)\right) M_\lambda.
\end{equation}
Assume $M_\lambda<\infty$. When $|a|\le 1/2$, we have $1-|a|^2\ge 3/4$ and $|1-\overline{a}z|\ge 1/2$, which gives
\[
H_a(z) \le \frac{2^{2s}}{K(3/4)} \lesssim \frac{1}{K(1)},
\]
and hence
\[
\int_\D H_a\, d\lambda \lesssim \frac{\lambda(\D)}{K(1)} \le M_\lambda.
\]
Now write $a = (1-h)\zeta$ with $\zeta\in\T$ and $0<h<1/2$. Pick the smallest integer $m\ge 1$ with $2^m h\ge 1$. For $0\le j\le m$, let $I_j$ be the arc centered at $\zeta$ of length $\ell_j = \min\{2^j h, 1\}$, and set $B_0 = Q_{I_0}$ and $B_j = Q_{I_j}\setminus Q_{I_{j-1}}$ for $1\le j\le m$. Then $\D = \bigcup_{j=0}^m B_j$ up to boundary arcs. Put $z = r\zeta e^{i\theta}$ with $|\theta|\le\pi$, and set $q = (1-h)r$. We have
\begin{align*}
|1-\overline{a}z|^2 &= (1-q)^2 + 4q\sin^2(\theta/2), \\
1-q &= h + (1-h)(1-r) \ge h + \frac{1}{2}(1-r).
\end{align*}
If $j\ge 1$ and $z\in B_j$, then either $1-r\ge\ell_{j-1}$ or $|\theta|\ge\pi\ell_{j-1}$. In the first case $|1-\overline{a}z|\ge\ell_{j-1}/2$; in the second,
\[
|1-\overline{a}z| \ge \begin{cases} 1-q > 3/4 \ge (3/4)\ell_{j-1}, & q<1/4, \\ 2\sqrt{q}|\sin(\theta/2)| \ge |\theta|/\pi \ge \ell_{j-1}, & q\ge 1/4. \end{cases}
\]
Thus $|1-\overline{a}z| \gtrsim 2^j h$ on $B_j$ for $j\ge 1$; on $B_0$ we use $|1-\overline{a}z|\ge h$. Since $h\le 1-|a|^2 = h(2-h)\le 2h$, for all $0\le j\le m$,
\[
H_a(z) \lesssim \frac{2^{-2sj}}{K(h)} \qquad (z\in B_j).
\]
It follows that
\begin{align*}
 \int_\D H_a d\lambda &= \sum_{j=0}^m \int_{B_j} H_a d\lambda \lesssim \sum_{j=0}^m \frac{2^{-2sj}}{K(h)} \lambda(Q_{I_j}) \\ &\le M_\lambda \sum_{j=0}^m 2^{-2sj} \frac{K(\ell_j)}{K(h)} \le M_\lambda \sum_{j=0}^m 2^{-2sj}\frac{K(2^j h)}{K(h)} \\ &\le M_\lambda \sum_{j\ge 0} 2^{-2sj}\varphi_K(2^j). 
\end{align*}
For $\sigma\le 2s$, monotonicity of $\varphi_K$ gives
\begin{gather*}
 \int_{2^j}^{2^{j+1}} \frac{\varphi_K(u)}{u^{1+\sigma}} du \ge \frac{1-2^{-\sigma}}{\sigma} 2^{-j\sigma}\varphi_K(2^j), \\ \sum_{j\ge 0} 2^{-2sj}\varphi_K(2^j) \le \sum_{j\ge 0} 2^{-j\sigma}\varphi_K(2^j) \le \frac{\sigma}{1-2^{-\sigma}}\int_1^\infty \frac{\varphi_K(u)}{u^{1+\sigma}} du < \infty. 
\end{gather*}
This proves \eqref{eq:Ha_lambda_est}, uniformly in $a$. We apply this estimate with $\lambda = \mathbf{1}_{S_\rho}\nu_g$. For each $0<\eta<1$,
\[
\frac{\nu_g(Q_I\cap S_\rho)}{K(|I|)} \le \begin{cases} \varepsilon_g(\eta), & 0<|I|\le\eta, \\ \nu_g(S_\rho)/K(\eta), & |I|>\eta. \end{cases}
\]
Therefore
\begin{align}
\label{eq:m_rho_est} m(\rho) := \sup_a \mu_a(S_\rho) &\lesssim \sup_I \frac{\nu_g(Q_I\cap S_\rho)}{K(|I|)} \nonumber\\ &\le C\left(\varepsilon_g(\eta) + \frac{\nu_g(S_\rho)}{K(\eta)}\right). 
\end{align}
Because $\nu_g(\D)\le K(1)\norm{g}_{D_{K,*}^s}^2 < \infty$, we have
\[
\nu_g(S_\rho) \longrightarrow 0,\qquad 0 \le \limsup_{\rho\rightarrow 1} m(\rho) \le C\varepsilon_g(\eta) \longrightarrow 0 \qquad (\eta\rightarrow 0).
\]
So $m(\rho)\to 0$. Fix $f\in D_K^s$ and put $f_r(z)=f(rz)$. Rotations do not change the $D_K^s$ norm. Using the Poisson integral
\[
f_r(z) = \frac{1}{2\pi}\int_0^{2\pi} P_r(t) f(e^{it}z) dt
\]
and Minkowski's inequality, we get $\norm{f_r}_{D_K^s} \le \norm{f}_{D_K^s}$. So $\sup_{0<r<1}\norm{f-f_r}_{D_K^s} \le 2\norm{f}_{D_K^s}$, and $f-f_r\to 0$ uniformly on compact subsets of $\D$ as $r\uparrow 1$. Since $T_g$ is compact, $\norm{T_g(f-f_r)}_{D_K^s}\to 0$. By Minkowski's inequality,
\begin{equation}
\label{eq:Tg_bdry_mink} \left(\sup_a \int_{S_\rho} |f|^2 d\mu_a\right)^{1/2} \le \norm{T_g(f-f_r)}_{D_K^s} + \norm{f_r}_\infty m(\rho)^{1/2}. 
\end{equation}
So $\limsup_{\rho\rightarrow 1}\left(\sup_a \int_{S_\rho} |f|^2 d\mu_a\right)^{1/2} \le \norm{T_g(f-f_r)}_{D_K^s}$ for every $r<1$. Letting $r\rightarrow 1$ gives $\lim_{\rho\rightarrow 1}\sup_a \int_{S_\rho} |f|^2 d\mu_a = 0$. Suppose \eqref{eq:Tg_compact_cond} fails. Since the constants in Theorem~\ref{thm:trace_embedding_DKs} do not depend on the measure, we can find $c>0$, $\rho_n\rightarrow 1$, $a_n\in\D$, and $f_n\in\dot{D}_K^s$ with $\norm{f_n}_{D_K^s}\le 1$ such that
\[
\int_{S_{\rho_n}} |f_n|^2\, d\mu_{a_n} \ge c.
\]
By Montel's theorem and Fatou's lemma, passing to a subsequence, $f_n\to f$ uniformly on compact subsets of $\D$ for some $f\in\dot{D}_K^s$ with $\norm{f}_{D_K^s}\le 1$. Since $T_g$ is compact, $\norm{T_g(f_n-f)}_{D_K^s}\to 0$. Using Minkowski's inequality and \eqref{eq:Tg_bdry_mink}, we get
\[
\left(\int_{S_{\rho_n}} |f_n|^2\, d\mu_{a_n}\right)^{1/2} \le \norm{T_g(f_n-f)}_{D_K^s} + \left(\sup_{a\in\D} \int_{S_{\rho_n}} |f|^2\, d\mu_a\right)^{1/2} \longrightarrow 0
\]
as $n\to\infty$, which contradicts the lower bound $c>0$. Necessity is proved.  Conversely, suppose \eqref{eq:Tg_compact_cond} holds. Put
\[
G = \norm{g}_{D_{K,*}^s}^2 = \sup_{a\in\D}\mu_a(\D) < \infty,\qquad A(\rho) = \sup_{a\in\D}\mathfrak{C}_{K,s,\cR}^{(b)}(\mathbf{1}_{S_\rho}\mu_a).
\]
Thus $A(\rho)\to 0$ as $\rho\rightarrow 1$. By Theorem~\ref{thm:trace_embedding_DKs}, for $u\in\dot{D}_K^s$,
\begin{align*}
 \int_{S_\rho} |u(z)|^2 d\mu_a(z) &= \int_\D |u(z)|^2 d(\mathbf{1}_{S_\rho}\mu_a)(z) \\ &\le C_0 \mathfrak{C}_{K,s,\cR}^{(b)}(\mathbf{1}_{S_\rho}\mu_a) \norm{u}_{D_{K,*}^s}^2 \\ &\le C_0 A(\rho) \norm{u}_{D_{K,*}^s}^2, 
\end{align*}
For $|z|\le\rho$, we have
\[
\int_{|z|\le\rho} |u(z)|^2\, d\mu_a(z) \le \mu_a(\D)\sup_{|z|\le\rho}|u(z)|^2 \le G\sup_{|z|\le\rho}|u(z)|^2.
\]
Adding this to the estimate on $S_\rho$ and taking $\sup_{a\in\D}$ gives
\begin{align*}
\norm{T_g u}_{D_K^s}^2 &= \sup_{a\in\D}\left(\int_{|z|\le\rho} |u|^2\, d\mu_a + \int_{S_\rho} |u|^2\, d\mu_a\right) \\
&\le G\sup_{|z|\le\rho}|u(z)|^2 + C_0 A(\rho)\norm{u}_{D_{K,*}^s}^2.
\end{align*}
Fix $\rho_0\in(0,1)$ with $A(\rho_0)<\infty$. Since $\sup_{|z|\le\rho_0}|u(z)| \lesssim \norm{u}_{D_{K,*}^s}$, we obtain $\norm{T_g u}_{D_K^s} \lesssim \norm{u}_{D_{K,*}^s}$. Writing $f=f(0)+u$ with $u\in\dot{D}_K^s$, we have
\[
T_g f = f(0)\bigl(g-g(0)\bigr) + T_g u
\]
and
\[
\norm{f(0)\bigl(g-g(0)\bigr)}_{D_K^s} = |f(0)|\sqrt{G},
\]
so $T_g$ is bounded on $D_K^s$.

Let $\{f_n\}\subset D_K^s$ satisfy $\sup_n \norm{f_n}_{D_K^s}\le M$ and $f_n\to 0$ uniformly on compact subsets of $\D$, and set $u_n = f_n - f_n(0)$. Then
\[
u_n(0)=0,\qquad \norm{u_n}_{D_{K,*}^s} = \norm{f_n}_{D_{K,*}^s} \le M,\qquad \sup_{|z|\le\rho}|u_n(z)| \le \sup_{|z|\le\rho}|f_n(z)| + |f_n(0)| \longrightarrow 0.
\]
For each fixed $\rho\in[\rho_0,1)$, the bounds above give
\begin{gather*}
 \norm{T_g u_n}_{D_K^s}^2 \le G\sup_{|z|\le\rho}|u_n(z)|^2 + C_0 M^2 A(\rho), \\ 0 \le \limsup_{n\to\infty}\norm{T_g u_n}_{D_K^s}^2 \le C_0 M^2 A(\rho) \longrightarrow 0 \qquad (\rho\rightarrow 1), \\ \norm{T_g f_n}_{D_K^s} \le |f_n(0)|\sqrt{G} + \norm{T_g u_n}_{D_K^s} \longrightarrow 0. 
\end{gather*}
Here we let $n\to\infty$ first for fixed $\rho$, and then let $\rho\rightarrow 1$. So $T_g$ is compact. Because every $\mu_a$ is finite, Theorem~\ref{thm:capacity_equivalence_main} gives
\[
\mathfrak{C}_{K,s,\cR}^{(b)}(\mathbf{1}_{S_\rho}\mu_a) \le \mathfrak{D}_{K,s,\cR}^{(b)}(\mathbf{1}_{S_\rho}\mu_a) \lesssim \mathfrak{C}_{K,s,\cR}^{(b)}(\mathbf{1}_{S_\rho}\mu_a)
\]
with constants not depending on $a$ and $\rho$. Taking $\sup_a$ and letting $\rho\rightarrow 1$ gives the same condition with $\mathfrak{D}$. \end{proof}

\subsection{Compactness of the Volterra operator II: the convergent case}
Theorem~\ref{thm:Tg_bounded_DKs} gives the boundedness condition in all cases. When $J_{K,s}<\infty$, the capacity condition holds automatically once $g\in D_K^s$, and $T_g$ is also compact.

\begin{theorem}\label{thm:Tg_compact_convergent} Suppose $K$ satisfies \eqref{eq:K_cond2} with $0<\sigma<2$ and $\frac{\sigma}{2}\le s<\infty$, and $J_{K,s}<\infty$. Then the inclusion $D_K^s \hookrightarrow H^\infty$ is compact. Also, for every $g\in\Hol(\D)$, $T_g : D_K^s \to D_K^s$ is compact if and only if
\begin{equation}
\label{eq:Tg_compact_conv_cond} g\in D_K^s. 
\end{equation}
\end{theorem}

\begin{proof} If $T_g$ is compact, it is bounded. Since $1\in D_K^s$ and $T_g 1 = g-g(0)$, we have
\[
\norm{g}_{D_{K,*}^s} = \norm{T_g 1}_{D_K^s} \le \norm{T_g}_{D_K^s\to D_K^s} < \infty.
\]
Since $g$ is analytic, $|g(0)|<\infty$, so $g\in D_K^s$. For the compact inclusion, fix $f\in D_K^s$. By \cite[Lemma 3.2]{SunWulan2021},
\begin{align*}
 |f(re^{i\theta}) - f(0)| &\lesssim \norm{f}_{D_K^s} \int_0^1 \frac{K^{1/2}(1-(rt)^2)}{(1-(rt)^2)^{\frac{s}{2}+1}} r dt \\ &= \norm{f}_{D_K^s} \int_0^r \frac{K^{1/2}(1-u^2)}{(1-u^2)^{\frac{s}{2}+1}} du \\ &\le C\norm{f}_{D_K^s} \int_{1-r}^1 \frac{\sqrt{K(t)}}{t^{1+s/2}} dt \le C J_{K,s} \norm{f}_{D_K^s} 
\end{align*}
In particular,
\begin{equation}
\label{eq:Hinfty_bound} \norm{f}_\infty \le |f(0)| + C J_{K,s}\norm{f}_{D_{K,*}^s} \le (1 + C J_{K,s})\norm{f}_{D_K^s}. 
\end{equation}
Thus the inclusion is continuous. For $0<R<r<1$, the same calculation over $[R,r]$ gives the sharper estimate
\begin{align}
\label{eq:Hinfty_bdry_est} |f(re^{i\theta}) - f(Re^{i\theta})| &\le C\norm{f}_{D_{K,*}^s} \int_{1-r}^{1-R} \frac{\sqrt{K(t)}}{t^{1+s/2}} dt \nonumber\\ &\le C\norm{f}_{D_{K,*}^s} \int_0^{1-R} \frac{\sqrt{K(t)}}{t^{1+s/2}} dt. 
\end{align}
Hence, for any $R\in(0,1)$,
\begin{equation}
\label{eq:Hinfty_split} \norm{f}_\infty \le \sup_{|z|\le R}|f(z)| + C\norm{f}_{D_{K,*}^s} \int_0^{1-R} \frac{\sqrt{K(t)}}{t^{1+s/2}}\, dt.
\end{equation}
Take a sequence $\{f_n\}\subset D_K^s$ with $\sup_n\norm{f_n}_{D_K^s}\le M$ such that $f_n\to 0$ uniformly on compact subsets of $\D$. Fixing $R\in(0,1)$ in \eqref{eq:Hinfty_split} and letting $n\to\infty$ gives
\[
\limsup_{n\to\infty}\norm{f_n}_\infty \le C M \int_0^{1-R} \frac{\sqrt{K(t)}}{t^{1+s/2}}\, dt.
\]
Because $J_{K,s}<\infty$, sending $R\rightarrow 1$ gives $\norm{f_n}_\infty \to 0$. Every bounded sequence in $D_K^s$ is locally uniformly bounded, so Montel's theorem gives a subsequence that converges uniformly on compact subsets of $\D$. Fatou's lemma places its limit in $D_K^s$. Applying the preceding argument to the differences shows convergence in $H^\infty$, proving compactness of $D_K^s \hookrightarrow H^\infty$. Now let $g\in D_K^s$. For every $h\in H^\infty$, $(T_g h)' = h g'$ and $T_g h(0)=0$, so
\begin{align}
\label{eq:Tg_Hinfty_bound} \norm{T_g h}_{D_K^s}^2 &= \sup_{a\in\D}\int_\D |h(z)|^2 d\mu_{g,a,K,s}(z) \nonumber\\ &\le \norm{h}_\infty^2 \sup_{a\in\D}\mu_{g,a,K,s}(\D) = \norm{h}_\infty^2 \norm{g}_{D_{K,*}^s}^2. 
\end{align}
Thus the second map in
\[
D_K^s \xhookrightarrow{\quad} H^\infty \xrightarrow{\ T_g\ } D_K^s
\]
is bounded, while the first is compact. Equivalently, for the subsequence just constructed,
\[
\norm{T_g f_n}_{D_K^s} \le \norm{g}_{D_{K,*}^s}\norm{f_n}_\infty \longrightarrow 0.
\]
This proves the sufficiency in \eqref{eq:Tg_compact_conv_cond}. For $u\in\dot{D}_K^s$, $u(0)=0$ in \eqref{eq:Hinfty_bound}, so
\[
\sup_{a\in\D}\int_\D |u|^2 d\mu_{g,a,K,s} \le C J_{K,s}^2 \norm{g}_{D_{K,*}^s}^2 \norm{u}_{D_{K,*}^s}^2.
\]
By the trace theorem and the capacity comparison, we get
\begin{equation}
\label{eq:auto_cap_bound} \sup_{a\in\D}\mathfrak{C}_{K,s,\cR}^{(b)}(\mu_{g,a,K,s}) \le \sup_{a\in\D}\mathfrak{D}_{K,s,\cR}^{(b)}(\mu_{g,a,K,s}) \lesssim J_{K,s}^2\norm{g}_{D_{K,*}^s}^2 < \infty. 
\end{equation}
So the capacity condition in Theorem~\ref{thm:Tg_bounded_DKs} holds automatically here. Together with Theorem~\ref{thm:Tg_bounded_DKs}, we see that $T_g$ is bounded if and only if it is compact when $J_{K,s}<\infty$. \end{proof}

\subsection{Boundedness of the Companion Operator $I_g$}
A boundedness result is in \cite{Sun2022}; we give a short proof here.

\begin{theorem}\label{thm:Ig_bounded_DKs} Suppose $K$ satisfies \eqref{eq:K_cond2} with $0<\sigma<2$ and $\frac{\sigma}{2}\le s<\infty$, and $g\in\mathcal{H}(\D)$. Then $I_g : D_K^s \to D_K^s$ is bounded if and only if
\[
g\in H^\infty(\D).
\]
\end{theorem}

\begin{proof} If $g\in H^\infty(\D)$, then $(I_g f)' = g f'$ and $I_g f(0)=0$, so
\[
\norm{I_g f}_{D_K^s} \le \norm{g}_\infty \norm{f}_{D_{K,*}^s} \le \norm{g}_\infty \norm{f}_{D_K^s}.
\]
Thus $I_g$ is bounded on $D_K^s$. On the other hand, suppose $I_g$ is bounded. For $z\in\D$, define $\ell_z(f) = f'(z)$ on $\dot{D}_K^s$ with norm $\norm{f}_{D_{K,*}^s}$. Since $|f'(z)| \lesssim_z \norm{f}_{D_{K,*}^s}$ and $\ell_z(\id)=1$, we have $0<\norm{\ell_z}<\infty$. Here $\id\in D_K^s$ because $A_s(Q_I)/K(|I|) \lesssim |I|^{s+2-\sigma}\le 1$ with $s+2-\sigma>0$. On $\dot{D}_K^s$, we have
\[
\ell_z \circ I_g = g(z)\ell_z,\qquad |g(z)|\norm{\ell_z} \le \norm{I_g}\norm{\ell_z}.
\]
So $|g(z)|\le\norm{I_g}$ for all $z\in\D$, which means $g\in H^\infty(\D)$. \end{proof}

\subsection{Characterization of Pointwise Multipliers $\mathcal{M}(D_K^s)$}
\begin{theorem}\label{thm:Mg_bounded_DKs} Suppose $K$ satisfies \eqref{eq:K_cond2} for some $0<\sigma<2$ and $\frac{\sigma}{2}\le s<\infty$, and let $g\in\mathcal{H}(\D)$. Then $M_g : D_K^s \to D_K^s$ is bounded if and only if
\begin{equation}
\label{eq:Mg_bounded_cond} g\in H^\infty(\D)\cap D_K^s \quad\text{and}\quad \sup_{a\in\D}\mathfrak{D}_{K,s,\cR}^{(b)}(\mu_{g,a,K,s}) < \infty. 
\end{equation}
\end{theorem}

\begin{proof} Assume \eqref{eq:Mg_bounded_cond} holds. Since $g\in D_K^s$ and $\sup_{a\in\D}\mathfrak{D}_{K,s,\cR}^{(b)}(\mu_{g,a,K,s})<\infty$, Theorem~\ref{thm:Tg_bounded_DKs} implies $T_g$ is bounded on $D_K^s$. Since $g\in H^\infty(\D)$, Theorem~\ref{thm:Ig_bounded_DKs} ensures $I_g$ is bounded on $D_K^s$. The identity
\[
M_g f(z) = f(0)g(0) + T_g f(z) + I_g f(z)
\]
holds. For every $f\in D_K^s$:
\begin{align*}
 \norm{M_g f}_{D_K^s} &\le |f(0)|\norm{g}_{D_K^s} + \norm{T_g f}_{D_K^s} + \norm{I_g f}_{D_K^s} \\ &\le \left(\norm{g}_{D_K^s} + \norm{T_g}_{D_K^s\to D_K^s} + \norm{I_g}_{D_K^s\to D_K^s}\right)\norm{f}_{D_K^s}. 
\end{align*}
Thus $M_g$ is bounded on $D_K^s$. Conversely, assume that $M_g : D_K^s \to D_K^s$ is bounded. Taking $f\equiv 1\in D_K^s$ gives
\[
\norm{g}_{D_K^s} \asymp \norm{M_g(1)}_{D_K^s} \le \norm{M_g} < \infty,
\]
so $g\in D_K^s$. For $e_c(f) = f(c)$, we have $0<\norm{e_c}<\infty$ and $M_g^* e_c = g(c)e_c$, so $|g(c)|\le\norm{M_g}$ for all $c\in\D$, i.e., $g\in H^\infty$. Since $g\in H^\infty(\D)$, Theorem~\ref{thm:Ig_bounded_DKs} ensures $I_g$ is bounded on $D_K^s$. Since
\[
T_g f = M_g f - f(0)g(0) - I_g f,
\]
we conclude that $T_g$ is bounded on $D_K^s$. Theorem~\ref{thm:Tg_bounded_DKs} yields
\[
\sup_{a\in\D}\mathfrak{D}_{K,s,\cR}^{(b)}(\mu_{g,a,K,s}) < \infty. \qedhere
\]
\end{proof}

\begin{remark}\label{rem:Galanopoulos_resolution} For $0<p,\lambda<1$, the Dirichlet--Morrey space $\mathcal{D}_p^\lambda$ corresponds to $D_K^s$ with $s=p$ and $K(t)=t^{p\lambda}$. Galanopoulos, Merch\'an, and Siskakis \cite{GMS2019} proved that $I_g$ is bounded if and only if $g\in H^\infty$. For $T_g$, denoted by $J_g$ in \cite{GMS2019}, $g\in\mathcal{Q}_p$ is necessary, while either $g\in\mathcal{W}_p$ or $g\in\mathcal{Q}_{p\lambda}$ is sufficient. The latter follows from their Theorem~4(1) by taking $q=p\lambda$, so that $\lambda=q/p$. For $M_g$, their Corollary~1 gives the necessary condition $g\in\mathcal{Q}_p\cap H^\infty$, and the sufficient conditions $g\in\mathcal{W}_p\cap H^\infty$ or $g\in\mathcal{Q}_{p\lambda}\cap H^\infty$. In the closing remarks of \cite{GMS2019}, they noted:

\begin{quote} \emph{``The complete description of the multiplier space $\mathcal{M}(\mathcal{D}_p^\lambda)$ and of the symbols $g$ for which $J_g$ is bounded on $\mathcal{D}_p^\lambda$, seems to be a hard problem.''} \end{quote}

Theorems~\ref{thm:Tg_bounded_DKs} and \ref{thm:Mg_bounded_DKs} answer this in matrix-capacity form under our hypotheses, though not in terms of a classical function space. \end{remark}

\begin{remark}\label{rem:comparison_conditions_DKs}
For $0<p,\lambda<1$, $s=p$, and $K(t)=t^{p\lambda}$, we compare the condition
\[
\sup_{a\in\D}\mathfrak{D}_{K,s,\cR}^{(b)}(\mu_{g,a,K,s}) < \infty
\]
with the partial results in \cite{GMS2019}.
\begin{enumerate}[\rm (1)]
\item If $g\in\mathcal{W}_p\cap H^\infty$, then $|g'(z)|^2(1-|z|^2)^p dA(z)$ is a $\mathcal{D}_p$-Carleson measure, so \cite{GMS2019} and Theorem~\ref{thm:Tg_bounded_DKs} show that the supremum above is finite. We do not assert full-disc matrix domination.
\item Testing on the functions $f_c(z) = (1-\bar c z)^{-p(1-\lambda)/2}\in\mathcal{D}_p^\lambda$ from \cite{GMS2019} yields the necessary condition $g\in\mathcal{Q}_p$.
\item We make no claim on strict inclusions between these symbol classes.
\end{enumerate}

\end{remark}

\subsection{Boundary capacity limit in the convergent case}
By Theorem~\ref{thm:Tg_compact_convergent}, every bounded Volterra operator is compact when $J_{K,s}<\infty$. The next result shows what the vanishing boundary capacity condition measures in this case. Write $D_{K,0}^s := \overline{\C[z]}^{D_K^s}$ for the closure of the polynomials in $D_K^s$.

\begin{proposition}\label{prop:bdry_polynomial_distance}
Let $K$ satisfy \eqref{eq:K_cond2} with $0<\sigma<2$ and $\frac{\sigma}{2}\le s<\infty$. Assume $J_{K,s}<\infty$ and $g\in D_K^s$. Then
\begin{align}
\label{eq:bdry_dist_equiv} \lim_{\rho\uparrow 1}\sup_{a\in\D}\mathfrak{C}_{K,s,\cR}^{(b)}(\mathbf{1}_{S_\rho}\mu_{g,a,K,s})
&\asymp \lim_{\rho\uparrow 1}\sup_{a\in\D}\mathfrak{D}_{K,s,\cR}^{(b)}(\mathbf{1}_{S_\rho}\mu_{g,a,K,s}) \nonumber\\
&\asymp \operatorname{dist}_{D_K^s}(g, D_{K,0}^s)^2,
\end{align}
where the implied constants depend only on $K,s,b$. In particular, the boundary capacity limit vanishes if and only if $g\in D_{K,0}^s$.
\end{proposition}

\begin{proof} Put $\nu_g = |g'|^2 dA_s$, $\mu_a = \mu_{g,a,K,s}$, and
\[
\varepsilon_g(\delta) = \sup_{0<|I|\le\delta}\frac{\nu_g(Q_I)}{K(|I|)},\qquad m_g(\rho) = \sup_a \mu_a(S_\rho).
\]
Here $\varepsilon_g(\delta)<\infty$ and $m_g(\rho)<\infty$. For $1/2\le\rho<1$, the test function $f(z)=z$ gives, uniformly in $a$,
\begin{gather*}
 \mathfrak{C}_{K,s,\cR}^{(b)}(\mathbf{1}_{S_\rho}\mu_a) \gtrsim \frac{1}{\norm{z}_{D_K^s}^2}\int_{S_\rho} |z|^2 d\mu_a \gtrsim \mu_a(S_\rho), \\ \sup_{\substack{f\in\dot{D}_K^s\\ \norm{f}_{D_K^s}\le 1}} \int_{S_\rho} |f|^2 d\mu_a \le C J_{K,s}^2 \mu_a(S_\rho). 
\end{gather*}
Inequality \eqref{eq:Hinfty_bound} gives the second bound. So the trace theorem and Theorem~\ref{thm:capacity_equivalence_main} give
\begin{equation}
\label{eq:bdry_mg_equiv} \sup_a \mathfrak{C}_{K,s,\cR}^{(b)}(\mathbf{1}_{S_\rho}\mu_a) \asymp \sup_a \mathfrak{D}_{K,s,\cR}^{(b)}(\mathbf{1}_{S_\rho}\mu_a) \asymp m_g(\rho). 
\end{equation}
Using \eqref{eq:Ha_lambda_est}, which only needs \eqref{eq:K_cond2}, we get
\[
m_g(\rho) \lesssim \sup_I \frac{\nu_g(Q_I\cap S_\rho)}{K(|I|)} \le \varepsilon_g(\delta) + \frac{\nu_g(S_\rho)}{K(\delta)}.
\]
Since $\nu_g(\D)<\infty$, letting $\rho\rightarrow 1$ first and then $\delta\rightarrow 0$ gives
\[
\lim_{\rho\rightarrow 1} m_g(\rho) \lesssim \lim_{\delta\rightarrow 0} \varepsilon_g(\delta).
\]
For the other side, take an arc $I$ centered at $\zeta\in\T$ with length $h<\min\{1/2, 1-\rho\}$, and put $a=(1-h)\zeta$. For $z\in Q_I$,
\[
Q_I\subset S_\rho,\qquad 1-|a|^2 \asymp h,\qquad |1-\overline{a}z| \lesssim h.
\]
By doubling of $K$,
\[
\frac{\nu_g(Q_I)}{K(h)} \lesssim \int_{Q_I}\frac{(1-|a|^2)^{2s}}{K(1-|a|^2)|1-\overline{a}z|^{2s}} d\nu_g(z) \le m_g(\rho).
\]
Taking the supremum over $0<|I|\le\delta$ and letting $\delta\rightarrow 0$ and $\rho\rightarrow 1$, we get
\begin{equation}
\label{eq:mg_eps_equiv} \lim_{\rho\rightarrow 1} m_g(\rho) \asymp \lim_{\delta\rightarrow 0} \varepsilon_g(\delta).
\end{equation}
Next we relate $\lim_{\delta\rightarrow 0}\varepsilon_g(\delta)$ to $D_{K,0}^s$. If $p$ is any polynomial, then $s+2-\sigma>0$ gives
\[
\frac{1}{K(h)}\int_{Q_I} |p'|^2\, dA_s \lesssim \norm{p'}_\infty^2 \frac{h^{s+2}}{K(h)} \lesssim \norm{p'}_\infty^2 h^{s+2-\sigma} \longrightarrow 0
\]
as $h\rightarrow 0$. For any $h\in D_K^s$, Minkowski's inequality on each $Q_I$ gives
\[
\sqrt{\varepsilon_g(\delta)} \le C\norm{g-h}_{D_K^s} + \sqrt{\varepsilon_h(\delta)}.
\]
Hence $\lim_{\delta\rightarrow 0}\varepsilon_h(\delta)=0$ for all $h\in D_{K,0}^s$, and taking the infimum over $h\in D_{K,0}^s$ gives
\begin{equation}
\label{eq:eps_le_dist} \lim_{\delta\rightarrow 0}\varepsilon_g(\delta) \lesssim \operatorname{dist}_{D_K^s}(g, D_{K,0}^s)^2.
\end{equation}
For the reverse bound, set $g_r(z) = g(rz)$ for $0<r<1$. By the Poisson integral formula,
\[
g'_r(z) = \frac{1}{2\pi}\int_{-\pi}^{\pi} P_r(t) e^{it} g'(e^{it}z)\, dt.
\]
Applying Jensen's inequality, we get
\[
\int_{Q_I} |g'_r|^2\, dA_s \le \frac{1}{2\pi}\int_{-\pi}^{\pi} P_r(t)\int_{Q_{e^{it}I}} |g'|^2\, dA_s\, dt,
\]
and therefore $\varepsilon_{g_r}(\delta) \le \varepsilon_g(\delta)$ and $\varepsilon_{g-g_r}(\delta) \le 4\varepsilon_g(\delta)$.
Since $g\in D_K^s$, then $g'\in L^2(dA_s)$. Writing $g(z)=\sum_{n\ge 0} a_n z^n$, we get
\begin{gather*}
 \int_\D |g'-g'_r|^2 dA_s = \sum_{n\ge 1} n^2|a_n|^2 (1-r^n)^2 \mathrm{B}(n, s+1) \longrightarrow 0, \\ \sum_{n\ge 1} n^2|a_n|^2 \mathrm{B}(n, s+1) = \int_\D |g'|^2 dA_s < \infty. 
\end{gather*}
So by the box norm equivalence, for each fixed $\delta>0$,
\[
\norm{g-g_r}_{D_K^s}^2 \lesssim 4\varepsilon_g(\delta) + \frac{1}{K(\delta)}\int_\D |g'-g'_r|^2 dA_s.
\]
For every $r<1$, the Taylor polynomials of $g_r$ converge uniformly with derivatives on $\overline{\D}$, so $g_r\in D_{K,0}^s$. Then
\begin{align*}
 \operatorname{dist}_{D_K^s}(g, D_{K,0}^s)^2 &\le \limsup_{r\rightarrow 1}\norm{g-g_r}_{D_K^s}^2 \\ &\lesssim \varepsilon_g(\delta). 
\end{align*}
Letting $\delta\rightarrow 0$ and using \eqref{eq:bdry_mg_equiv}--\eqref{eq:eps_le_dist} gives \eqref{eq:bdry_dist_equiv}. All the limits as $\rho\rightarrow 1$ exist by monotonicity. \end{proof}

For any polynomial $p$, testing on $1$ and using \eqref{eq:Tg_Hinfty_bound} gives
\[
\norm{g-p}_{D_{K,*}^s} \le \norm{T_g - T_p}_{D_K^s\to D_K^s} \le C\norm{g-p}_{D_{K,*}^s}.
\]
Adding $g(0)-p(0)$ to $p$ does not change $T_p$. Hence each capacity limit in \eqref{eq:bdry_dist_equiv} is equivalent to
\[
\inf_{p\in\C[z]} \norm{T_g - T_p}_{D_K^s\to D_K^s}^2.
\]
Here every $T_g$ is compact. The bound above shows that $T_g$ is a norm limit of Volterra operators with polynomial symbols if and only if $g\in D_{K,0}^s$. This concerns approximation by polynomial symbols, not the essential norm, which is $0$ here. We do not claim whether $D_{K,0}^s$ is strictly smaller than $D_K^s$.

\section{Derivative Trace Embeddings $\frac{d}{dz} : D_K^s \to L^2(\Phi dA)$}\label{sec:derivative_embeddings}

\subsection{Dyadic Capacity Gauges and Whitney Decompositions}
The constants below do not depend on the dyadic grid. In the proof of Theorem~\ref{thm:diff-op}(i) we also show that one fixed grid is enough. Let $\mathcal{D}$ be a standard dyadic grid on $\T$. For $I\in\mathcal{D}$, set
\[
Q_I^{\mathrm{up}} := \left\{re^{i\theta}\in\D : 1-|I|\le r < 1-\frac{|I|}{2},\ e^{i\theta}\in I\right\}.
\]
For a locally integrable weight $\Phi\ge 0$ on $\D$, define
\begin{align}
 h_{\Phi}^s(I) &:= \frac{1}{|I|^{s+2}}\int_{Q_I^{\mathrm{up}}} \Phi(z) dA(z), \label{eq:hPhi_s_def}\\ h_{\Phi_\rho}^s(I) &:= \frac{1}{|I|^{s+2}}\int_{Q_I^{\mathrm{up}}\cap\{|z|>\rho\}} \Phi(z) dA(z), \label{eq:hPhirho_s_def} 
\end{align}
where $\Phi_\rho := \mathbf{1}_{\{|z|>\rho\}}\Phi$.

\begin{definition}\label{def:BK2_gauge_def} For a nonnegative sequence $h=\{h(I)\}_{I\in\mathcal{D}}$, we define its $\mathcal{B}_K^2(\mathcal{D})$ gauge by
\begin{equation}
\label{eq:BK2_gauge_def} \norm{h}_{\mathcal{B}_K^2(\mathcal{D})} := \sup\left\{\sum_{I\in\mathcal{D}} d_I h(I) : d_I\ge 0,\ \sup_{J\in\mathcal{D}}\frac{1}{K(|J|)}\sum_{I\subseteq J} d_I \le 1\right\}. 
\end{equation}
\end{definition}

\begin{lemma}\label{lem:QI_decomp_whitney} \cite{HuZhou2026a} For every $I\in\mathcal{D}$,
\[
Q_I^{\mathrm{up}} = \bigsqcup_{\nu=1}^{N_0} Q_{I,\nu}
\]
up to sets of area zero, with $A_s(Q_{I,\nu})\asymp |I|^{s+2}$. Define the $L^2(dA_s)$-normalized test functions
\begin{equation}
\label{eq:b_Inu_def} b_{I,\nu} := A_s(Q_{I,\nu})^{-\frac{1}{2}} \mathbf{1}_{Q_{I,\nu}}. 
\end{equation}
Then the following lower bound holds:
\begin{equation}
\label{eq:Bb_bInu_lower} |B_b b_{I,\nu}(z)| \gtrsim |I|^{-\frac{s+2}{2}},\qquad \forall z\in Q_{I,\nu}. 
\end{equation}
\end{lemma}

\begin{proof} Put $h=|I|$. Choose a fixed polar subdivision with pieces of angular width at most $\varepsilon_b h$, where $(b+2)\arctan(2\varepsilon_b) < \pi/3$. For $z,w$ in the same piece,
\[
\operatorname{Re}(1-z\bar w) \ge 1-|z||w| \ge h/2,\qquad |\operatorname{Im}(1-z\bar w)| \le \varepsilon_b h.
\]
Hence
\[
|(b+2)\arg(1-z\bar w)| \le (b+2)\arctan(2\varepsilon_b) < \pi/3,\qquad \operatorname{Re}\frac{1}{(1-z\bar w)^{b+2}} \ge \frac{1}{2|1-z\bar w|^{b+2}}.
\]
The number of pieces and all comparison constants depend only on the fixed parameters, not on the level or rotation of the grid. Since $|1-z\bar w|\asymp |I|$, taking real parts gives
\begin{equation}
\label{eq:Bb_bInu_est} |B_b b_{I,\nu}(z)| = \left|\frac{c_b}{A_s(Q_{I,\nu})^{\frac{1}{2}}}\int_{Q_{I,\nu}} \frac{dA_b(w)}{(1-z\bar w)^{2+b}}\right| \gtrsim \frac{1}{|I|^{\frac{s+2}{2}}}\frac{1}{|I|^{2+b}} A_b(Q_{I,\nu}) \asymp |I|^{-\frac{s+2}{2}}. \qedhere 
\end{equation}
\end{proof}

\begin{lemma}\label{lem:dyadic_sum_tree_packing} Suppose $K$ satisfies \eqref{eq:K_cond1} and \eqref{eq:K_cond2} for some $0<\sigma<2$. Let $\{d_I\}_{I\in\mathcal{D}}$ be a nonnegative sequence satisfying
\[
\sup_{J\in\mathcal{D}}\frac{1}{K(|J|)}\sum_{I\subseteq J} d_I \le 1.
\]
For any arc $E\subseteq\T$, define
\begin{equation}
\label{eq:IE_def} \mathcal{I}(E) = \{I\in\mathcal{D} : Q_I^{\mathrm{up}}\cap Q_E\neq\emptyset\}, 
\end{equation}
then
\begin{equation}
\label{eq:sum_dI_IE} \sum_{I\in\mathcal{I}(E)} d_I \lesssim K(|E|). 
\end{equation}
\end{lemma}

\begin{proof} Note that $Q_I^{\mathrm{up}}\cap Q_E\neq\emptyset \Longrightarrow |I|\lesssim |E|$. We split the sum into two cases:

\noindent\textbf{Case 1:} $I\subseteq E$. Let $\mathcal{M}(E)$ be the collection of maximal dyadic subintervals of $E$. Every dyadic interval $I\subseteq E$ lies in a unique $J\in\mathcal{M}(E)$. Moreover,
\[
\sum_{I\subseteq J} d_I \le K(|J|).
\]
The maximal dyadic subintervals of $E$ form at most two Whitney chains near the two endpoints of $E$, plus at most one central interval, whose lengths decrease geometrically, as in \cite{HuZhou2026a}. Therefore,
\begin{align}
\label{eq:case1_est} \sum_{I\subseteq E,\, I\in\mathcal{I}(E)} d_I &= \sum_{J\in\mathcal{M}(E)}\sum_{I\subseteq J} d_I \le \sum_{J\in\mathcal{M}(E)} K(|J|) \lesssim \sum_{j=0}^\infty K(2^{-j}|E|) \nonumber\\ &= \sum_{j=0}^\infty K(|E|)\frac{K(2^{-j}|E|)}{K(|E|)} \le K(|E|)\sum_{j=0}^\infty \varphi_K(2^{-j}) \nonumber\\ &\lesssim K(|E|)\left(1 + \int_0^1 \frac{\varphi_K(s)}{s} ds\right) \lesssim K(|E|). 
\end{align}
The last estimate uses that, for all $j\ge 1$ and $s\in[2^{-j}, 2^{-(j-1)}]$, $\varphi_K(2^{-j})\le \varphi_K(s)$, so
\begin{equation}
\label{eq:phiK_step} \int_{2^{-j}}^{2^{-(j-1)}} \frac{\varphi_K(s)}{s} ds \ge \varphi_K(2^{-j})\int_{2^{-j}}^{2^{-(j-1)}} \frac{ds}{s} = \varphi_K(2^{-j})\ln 2, 
\end{equation}
and summing over $j\ge 1$ gives
\begin{equation}
\label{eq:phiK_sum} \sum_{j=1}^\infty \varphi_K(2^{-j}) \le \frac{1}{\ln 2}\int_0^1 \frac{\varphi_K(s)}{s} ds. 
\end{equation}
\noindent\textbf{Case 2:} $I\not\subseteq E$. Such intervals meet an endpoint of $E$ and satisfy $|I|<2|E|$. For each $m\ge 0$, at most two intervals $I\in\mathcal{I}(E)$ with $I\not\subseteq E$ have length $2^{-m}|E|$. By doubling and the hypothesis,
\begin{equation}
\label{eq:case2_est} \sum_{I\not\subseteq E,\, I\in\mathcal{I}(E)} d_I \lesssim \sum_{m=0}^\infty K(2^{-m}|E|) \le K(|E|)\sum_{m=0}^\infty \varphi_K(2^{-m}) \lesssim K(|E|). 
\end{equation}
Combining Cases~1 and 2 proves the lemma. \end{proof}

\subsection{Characterization of the Differentiation Operator}
\begin{theorem}\label{thm:diff-op} Suppose $K$ satisfies \eqref{eq:K_cond1} and \eqref{eq:K_cond2} for some $0<\sigma<2$ and $\frac{\sigma}{2}\le s<\infty$, and let $\Phi\ge 0$ be a locally integrable weight on $\D$.

\begin{enumerate}[\rm (i)]
\item The differentiation operator $\frac{d}{dz} : D_K^s \to L^2(\Phi dA)$ is bounded, that is,
\begin{equation}
\label{eq:diff_bounded_ineq} \int_\D |f'(z)|^2 \Phi(z) dA(z) \le C \norm{f}_{D_{K,*}^s}^2,\qquad \forall f\in D_K^s, 
\end{equation}
if and only if, uniformly over dyadic systems on $\T$,
\begin{equation}
\label{eq:diff_bounded_gauge} \sup_{\mathcal{D}} \norm{h_{\Phi}^s}_{\mathcal{B}_K^2(\mathcal{D})} < \infty. 
\end{equation}
\item The differentiation operator $\frac{d}{dz} : D_K^s \to L^2(\Phi dA)$ is compact if and only if it is bounded and
\begin{equation}
\label{eq:diff_compact_gauge} \lim_{\rho\to 1^-}\sup_{\mathcal{D}} \norm{h_{\Phi_\rho}^s}_{\mathcal{B}_K^2(\mathcal{D})} = 0, 
\end{equation}
where the supremum is taken over all dyadic systems $\mathcal{D}$ on $\T$. \end{enumerate}

\end{theorem}

\subsection{Complete Proofs for Theorem~\ref{thm:diff-op}}
\begin{proof}[Proof of Theorem~\ref{thm:diff-op}(i): Sufficiency] Assume \eqref{eq:diff_bounded_gauge}. For any $f\in D_K^s$ and $I\in\mathcal{D}$, define
\begin{equation}
\label{eq:dIs_def} d_{I,s}(f) := |I|^{s+2}\sup_{z\in Q_I^{\mathrm{up}}} |f'(z)|^2. 
\end{equation}
For any $J\in\mathcal{D}$, we have $1-|z|^2\asymp |I|$ on the slight enlargement $\widetilde{Q}_I^{\mathrm{up}}$, so the sub-mean-value property of $f'$ gives
\begin{equation}
\label{eq:dIs_submean} \frac{1}{K(|J|)}\sum_{I\subseteq J} d_{I,s}(f) \lesssim \frac{1}{K(|J|)}\sum_{I\subseteq J}\int_{\widetilde{Q}_I^{\mathrm{up}}} |f'(z)|^2 dA_s(z). 
\end{equation}
These enlargements overlap finitely and lie in $Q_{J^*}$, with $|J^*|\asymp |J|$. Doubling gives
\begin{equation}
\label{eq:dIs_doubling} \frac{1}{K(|J|)}\sum_{I\subseteq J} d_{I,s}(f) \lesssim \frac{1}{K(|J|)}\int_{Q_{J^*}} |f'(z)|^2 dA_s(z) \lesssim \norm{f}_{D_{K,*}^s}^2, 
\end{equation}
so
\[
\frac{1}{K(|J|)}\sum_{I\subseteq J} \frac{d_{I,s}(f)}{\norm{f}_{D_{K,*}^s}^2} \lesssim 1.
\]
We now decompose the integral over $\D$:
\begin{align}
\label{eq:diff_suff_est} \int_\D |f'(z)|^2 \Phi(z) dA(z) &= \sum_{I\in\mathcal{D}}\int_{Q_I^{\mathrm{up}}} |f'(z)|^2 \Phi(z) dA(z) \nonumber\\ &\le \sum_{I\in\mathcal{D}}\left(\sup_{z\in Q_I^{\mathrm{up}}} |f'(z)|^2\right)\int_{Q_I^{\mathrm{up}}} \Phi(z) dA(z) \nonumber\\ &= \sum_{I\in\mathcal{D}} d_{I,s}(f)\frac{\int_{Q_I^{\mathrm{up}}} \Phi(z) dA(z)}{|I|^{s+2}} \nonumber\\ &= \sum_{I\in\mathcal{D}} d_{I,s}(f) h_{\Phi}^s(I) \nonumber\\ &\lesssim \norm{h_{\Phi}^s}_{\mathcal{B}_K^2(\mathcal{D})}\norm{f}_{D_{K,*}^s}^2, 
\end{align}
which proves the sufficiency for boundedness. \end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:diff-op}(i): Necessity] Suppose \eqref{eq:diff_bounded_ineq} holds with best constant $C_{\mathrm{best}}$. For any nonnegative sequence $\{d_I\}_{I\in\mathcal{D}}$ satisfying
\[
\sup_{J\in\mathcal{D}}\frac{1}{K(|J|)}\sum_{I\subseteq J} d_I \le 1,
\]
we first assume finite support, since the general case follows by monotone truncation. Let $\{\epsilon_{I,\nu}\}$ be independent Rademacher random variables indexed by $I\in\mathcal{D}$ and $\nu\in\{1,\dots,N_0\}$. Define the random test function
\begin{equation}
\label{eq:G_eps_def} G_\epsilon(w) := \sum_{I\in\mathcal{D}}\sum_{\nu=1}^{N_0} \epsilon_{I,\nu} d_I^{1/2} b_{I,\nu}(w), 
\end{equation}
where $b_{I,\nu} = A_s(Q_{I,\nu})^{-1/2}\chi_{Q_{I,\nu}}$. Since $\{Q_{I,\nu}\}$ are mutually disjoint:
\begin{equation}
\label{eq:G_eps_sq} |G_\epsilon(w)|^2 = \sum_{I\in\mathcal{D}}\sum_{\nu=1}^{N_0} d_I |b_{I,\nu}(w)|^2. 
\end{equation}
For any arc $E\subseteq\T$, by Lemma~\ref{lem:dyadic_sum_tree_packing}:
\begin{equation}
\label{eq:G_eps_TKs} \frac{1}{K(|E|)}\int_{Q_E} |G_\epsilon(w)|^2 dA_s(w) \le \frac{1}{K(|E|)}\sum_{I\in\mathcal{I}(E)}\sum_{\nu=1}^{N_0} d_I \frac{1}{A_s(Q_{I,\nu})}\int_{Q_{I,\nu}} dA_s \lesssim \sum_{I\in\mathcal{I}(E)}\frac{d_I}{K(|E|)} \lesssim 1. 
\end{equation}
Thus $\norm{G_\epsilon}_{T_K^s}\lesssim 1$ uniformly in signs $\epsilon$. By Lemma~\ref{lem:Bb-bounded}, $\norm{B_b G_\epsilon}_{T_K^s}\lesssim 1$. Define
\begin{equation}
\label{eq:F_eps_def} F_\epsilon(z) := \int_0^z B_b G_\epsilon(\xi) d\xi \Longrightarrow F'_\epsilon(z) = B_b G_\epsilon(z),\quad F_\epsilon(0)=0,\quad \norm{F_\epsilon}_{D_{K,*}^s}\lesssim 1. 
\end{equation}
By the boundedness of $\frac{d}{dz}$, we have
\[
\int_\D |B_b G_\epsilon(z)|^2 \Phi(z) dA(z) = \int_\D |F'_\epsilon(z)|^2 \Phi(z) dA(z) \lesssim C_{\mathrm{best}}.
\]
Taking the expectation $\mathbb{E}_\epsilon$ and using the orthogonality of the independent Rademacher variables $\{\epsilon_{I,\nu}\}$ gives
\begin{align}
\label{eq:Rademacher_orthog} C_{\mathrm{best}} &\gtrsim \mathbb{E}_\epsilon \int_\D |B_b G_\epsilon(z)|^2 \Phi(z) dA(z) = \int_\D \mathbb{E}_\epsilon |B_b G_\epsilon(z)|^2 \Phi(z) dA(z) \nonumber\\ &= \int_\D \sum_{I\in\mathcal{D}}\sum_{\nu=1}^{N_0} d_I |B_b b_{I,\nu}(z)|^2 \Phi(z) dA(z) \nonumber\\ &= \sum_{J\in\mathcal{D}}\sum_{\tilde\nu=1}^{N_0} \int_{Q_{J,\tilde\nu}} \sum_{I\in\mathcal{D}}\sum_{\nu=1}^{N_0} d_I |B_b b_{I,\nu}(z)|^2 \Phi(z) dA(z) \nonumber\\ &\ge \sum_{J\in\mathcal{D}}\sum_{\tilde\nu=1}^{N_0} \int_{Q_{J,\tilde\nu}} d_J |B_b b_{J,\tilde\nu}(z)|^2 \Phi(z) dA(z). 
\end{align}
Applying the lower bound from Lemma~\ref{lem:QI_decomp_whitney} ($|B_b b_{J,\tilde\nu}(z)| \gtrsim |J|^{-\frac{s+2}{2}}$ on $Q_{J,\tilde\nu}$):
\begin{align}
\label{eq:diff_nec_final} C_{\mathrm{best}} &\gtrsim \sum_{J\in\mathcal{D}}\sum_{\tilde\nu=1}^{N_0} \frac{d_J}{|J|^{s+2}}\int_{Q_{J,\tilde\nu}} \Phi(z) dA(z) \nonumber\\ &= \sum_{J\in\mathcal{D}} \frac{d_J}{|J|^{s+2}}\int_{Q_J^{\mathrm{up}}} \Phi(z) dA(z) = \sum_{J\in\mathcal{D}} d_J h_{\Phi}^s(J). 
\end{align}
Taking the supremum over all admissible sequences $\{d_J\}$ shows
\[
\norm{h_{\Phi}^s}_{\mathcal{B}_K^2(\mathcal{D})} \lesssim C_{\mathrm{best}} < \infty.
\]
Both directions hold on any fixed standard dyadic grid $\mathcal{D}$, with constants independent of $\mathcal{D}$ and $\Phi$. For any measurable $\Phi\ge 0$, write
\[
\mathcal{E}(\Phi) := \sup_{\substack{f\in\dot{D}_K^s\\ \norm{f}_{D_{K,*}^s}\le 1}} \int_\D |f'(z)|^2 \Phi(z)\, dA(z).
\]
Combining the two bounds gives
\[
\mathcal{E}(\Phi) \lesssim \norm{h_{\Phi}^s}_{\mathcal{B}_K^2(\mathcal{D})} \lesssim \mathcal{E}(\Phi),
\]
with implied constants depending only on $K,s,b$. When $\Phi$ is not assumed locally integrable, put
\[
\Phi_m = \min\{\Phi, m\}\mathbf{1}_{\{|z|\le 1-1/m\}},\qquad m\ge 2.
\]
By monotone convergence,
\begin{align*}
\mathcal{E}(\Phi) &= \sup_{m\ge 2} \mathcal{E}(\Phi_m), \\
\norm{h_{\Phi}^s}_{\mathcal{B}_K^2(\mathcal{D})} &= \sup_{m\ge 2} \norm{h_{\Phi_m}^s}_{\mathcal{B}_K^2(\mathcal{D})},
\end{align*}
so the comparison remains valid when both sides are $\infty$. Hence, for any fixed grid $\mathcal{D}_0$,
\[
\norm{h_{\Phi}^s}_{\mathcal{B}_K^2(\mathcal{D}_0)} \le \sup_{\mathcal{D}} \norm{h_{\Phi}^s}_{\mathcal{B}_K^2(\mathcal{D})} \lesssim \norm{h_{\Phi}^s}_{\mathcal{B}_K^2(\mathcal{D}_0)}.
\]
The same constants work for $\Phi_\rho = \mathbf{1}_{\{|z|>\rho\}}\Phi$ and for any family of weights. So in \eqref{eq:diff_bounded_gauge} and \eqref{eq:diff_compact_gauge}, we can just use one fixed grid instead of taking the supremum over all grids. \end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:diff-op}(ii): Sufficiency] Suppose $\frac{d}{dz}$ is bounded and
\[
\lim_{\rho\to 1^-}\sup_{\mathcal{D}} \norm{h_{\Phi_\rho}^s}_{\mathcal{B}_K^2(\mathcal{D})} = 0.
\]
Let $\{f_n\}$ be a bounded sequence in $D_K^s$ with $\norm{f_n}_{D_{K,*}^s}\le M$, such that $f_n\to 0$ uniformly on compact subsets of $\D$. By Cauchy's integral formula, $f'_n\to 0$ uniformly on compact subsets. Given $\epsilon>0$, choose $\rho\in(0,1)$ so that
\[
\sup_{\mathcal{D}} \norm{h_{\Phi_\rho}^s}_{\mathcal{B}_K^2(\mathcal{D})} < \epsilon.
\]
Then by Theorem~\ref{thm:diff-op}(i):
\begin{equation}
\label{eq:diff_comp_outer} \int_{|z|>\rho} |f'_n(z)|^2 \Phi(z) dA(z) = \int_\D |f'_n(z)|^2 \Phi_\rho(z) dA(z) \lesssim \epsilon \norm{f_n}_{D_{K,*}^s}^2 \le \epsilon M^2. 
\end{equation}
On the compact set $\{|z|\le\rho\}$, since $f'_n\to 0$ uniformly on compact subsets of $\D$, there exists $N_1$ such that for all $n\ge N_1$:
\begin{equation}
\label{eq:diff_comp_inner} \int_{|z|\le\rho} |f'_n(z)|^2 \Phi(z) dA(z) \le \epsilon \int_{|z|\le\rho} \Phi(z) dA(z) \lesssim \epsilon. 
\end{equation}
Combining the two estimates gives
\[
\lim_{n\to\infty}\int_\D |f'_n(z)|^2 \Phi(z) dA(z) = 0,
\]
which proves that $\frac{d}{dz} : D_K^s \to L^2(\Phi dA)$ is compact. \end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:diff-op}(ii): Necessity] Suppose $\frac{d}{dz} : D_K^s \to L^2(\Phi dA)$ is compact. Then it is bounded. We prove \eqref{eq:diff_compact_gauge} by contradiction. If \eqref{eq:diff_compact_gauge} fails, we can find $\epsilon_0>0$, a sequence $\rho_n\to 1^-$, and dyadic grids $\mathcal{D}_n$ such that
\begin{equation}
\label{eq:diff_comp_contra} \norm{h_{\Phi_{\rho_n}}^s}_{\mathcal{B}_K^2(\mathcal{D}_n)} \ge \epsilon_0. 
\end{equation}
For each $n$, the definition of the gauge gives a finitely supported nonnegative sequence $\{d_{I,n}\}_{I\in\mathcal{D}_n}$ satisfying
\[
\sup_{J\in\mathcal{D}_n}\frac{1}{K(|J|)}\sum_{I\subseteq J} d_{I,n} \le 1
\]
such that
\begin{equation}
\label{eq:diff_comp_sum} \sum_{I\in\mathcal{D}_n} d_{I,n} h_{\Phi_{\rho_n}}^s(I) \ge \frac{\epsilon_0}{2}. 
\end{equation}
Since $\Phi_{\rho_n}$ is supported in $\{|z|>\rho_n\}$, we may assume $d_{I,n}=0$ whenever $Q_I^{\mathrm{up}}\cap\{|z|>\rho_n\}=\emptyset$. Let $\{\epsilon_{I,\nu}\}$ be independent Rademacher variables, and construct
\begin{equation}
\label{eq:G_F_eps_n} G_{\epsilon,n}(w) := \sum_{I\in\mathcal{D}_n}\sum_{\nu=1}^{N_0} \epsilon_{I,\nu} d_{I,n}^{1/2} b_{I,\nu}(w),\qquad F_{\epsilon,n}(z) := \int_0^z B_b G_{\epsilon,n}(\xi) d\xi. 
\end{equation}
As in the necessity proof of Part~(i), $\norm{F_{\epsilon,n}}_{D_{K,*}^s}\lesssim \norm{G_{\epsilon,n}}_{T_K^s}\lesssim 1$, and
\begin{equation}
\label{eq:diff_comp_exp} \mathbb{E}_\epsilon \int_\D |F'_{\epsilon,n}(z)|^2 \Phi_{\rho_n}(z) dA(z) \ge c\sum_{I\in\mathcal{D}_n} d_{I,n} h_{\Phi_{\rho_n}}^s(I) \ge \frac{c\epsilon_0}{2}. 
\end{equation}
Thus, for each $n$, there exists a sign choice $\epsilon_n$ such that the function $F_n := F_{\epsilon_n,n}$ satisfies
\begin{equation}
\label{eq:Fn_lower} \int_\D |F'_n(z)|^2 \Phi_{\rho_n}(z) dA(z) \ge c_0 > 0,\qquad \text{with } \norm{F_n}_{D_{K,*}^s}\lesssim 1,\quad F_n(0)=0. 
\end{equation}
\noindent\textbf{Claim:} $F_n\to 0$ uniformly on every compact subset of $\D$.

\begin{proof}[Proof of Claim] Let $G_n = G_{\epsilon_n,n}$, so that $F'_n(z) = B_b G_n(z)$. If $Q_I^{\mathrm{up}}\cap\{|z|>\rho_n\}\neq\emptyset$, then $Q_I^{\mathrm{up}}\subseteq\{|z|>1-C_0(1-\rho_n)\}$ for some absolute constant $C_0>1$. Since $d_{I,n}=0$ when $Q_I^{\mathrm{up}}\cap\{|z|>\rho_n\}=\emptyset$, the support of $G_n$ satisfies
\begin{equation}
\label{eq:supp_Gn} \operatorname{supp} G_n \subseteq \{w\in\D : |w|>1-C_0(1-\rho_n)\}. 
\end{equation}
Moreover, $\norm{G_n}_{T_K^s}\lesssim 1$, which implies
\[
\int_\D |G_n(w)|^2 dA_s(w) \lesssim 1.
\]
Let $K_0\subset\D$ be any compact subset. For $z\in K_0$ and $w\in\operatorname{supp} G_n$, $|1-z\bar w|^{-(2+b)} \lesssim 1$. Applying Cauchy--Schwarz:
\begin{align}
\label{eq:Fn_prime_unif} |F'_n(z)|^2 = |B_b G_n(z)|^2 &= \left|\int_\D \frac{c_b G_n(w)}{(1-z\bar w)^{2+b}} dA_b(w)\right|^2 \nonumber\\ &\lesssim \left(\int_{|w|>1-C_0(1-\rho_n)} |G_n(w)|(1-|w|^2)^{s/2}(1-|w|^2)^{b-s/2} dA(w)\right)^2 \nonumber\\ &\le \left(\int_\D |G_n(w)|^2 dA_s(w)\right)\left(\int_{|w|>1-C_0(1-\rho_n)} (1-|w|^2)^{2b-s} dA(w)\right) \nonumber\\ &\lesssim \int_0^{C_0(1-\rho_n)} t^{2b-s} dt \simeq (1-\rho_n)^{2b-s+1}. 
\end{align}
Since $2b-s+1>0$, we have $(1-\rho_n)^{2b-s+1}\to 0$ as $n\to\infty$. Thus $F'_n\to 0$ uniformly on $K_0$. Since $F_n(0)=0$, $F_n\to 0$ uniformly on compact subsets of $\D$, proving the Claim. \end{proof}

Since $\frac{d}{dz} : D_K^s \to L^2(\Phi dA)$ is compact and $\{F_n\}$ is bounded in $D_K^s$ with $F_n\to 0$ uniformly on compact subsets, the same compact-subsequence argument as in Lemma~\ref{lem:compactness_criterion_DKs} implies
\begin{equation}
\label{eq:Fn_L2_zero} \int_\D |F'_n(z)|^2 \Phi(z) dA(z) \to 0 \qquad \text{as } n\to\infty. 
\end{equation}
This contradicts \eqref{eq:Fn_lower}, because
\begin{equation}
\label{eq:Fn_L2_contra} \int_\D |F'_n(z)|^2 \Phi(z) dA(z) \ge \int_\D |F'_n(z)|^2 \Phi_{\rho_n}(z) dA(z) \ge c_0 > 0. 
\end{equation}
This completes the proof of Theorem~\ref{thm:diff-op}. \end{proof}

\section{Composition Operators on $D_K^s$}\label{sec:composition_operators} Let $\varphi$ be an analytic self-map of $\D$. The composition operator $C_\varphi$ is defined by
\begin{equation}
\label{eq:Cphi_def} C_\varphi f(z) := f(\varphi(z)),\qquad z\in\D,\quad f\in\mathcal{H}(\D). 
\end{equation}
The area formula for analytic maps gives
\begin{align}
\label{eq:Cphi_area} \norm{C_\varphi f}_{D_{K,*}^s}^2 &= \sup_{a\in\D}\frac{(1-|a|^2)^s}{K(1-|a|^2)}\int_\D |(f\circ\varphi)'(z)|^2 \frac{(1-|a|^2)^s(1-|z|^2)^s}{|1-\bar a z|^{2s}} dA(z) \nonumber\\ &= \sup_{a\in\D}\int_\D |f'(\zeta)|^2 \mathcal{M}_{K,s,\varphi,a}(\zeta) dA(\zeta). 
\end{align}
For constant $\varphi$, set $\mathcal{M}_{K,s,\varphi,a}=0$; otherwise count preimages with multiplicity almost everywhere. The counting weight $\mathcal{M}_{K,s,\varphi,a}(\zeta)$ on $\D$ is defined by:
\begin{equation}
\label{eq:MKsa_def} \mathcal{M}_{K,s,\varphi,a}(\zeta) := \frac{(1-|a|^2)^{2s}}{K(1-|a|^2)}\sum_{\varphi(z)=\zeta} \frac{(1-|z|^2)^s}{|1-\bar a z|^{2s}},\qquad \zeta\in\D. 
\end{equation}
For a dyadic system $\mathcal{D}$ on $\T$, we define
\begin{align}
 h_{a,K,s}^\varphi(I) &:= \frac{1}{|I|^{s+2}}\int_{Q_I^{\mathrm{up}}} \mathcal{M}_{K,s,\varphi,a}(\zeta) dA(\zeta), \label{eq:haKs_def}\\ H_{a,K,s,\rho}^\varphi(I) &:= \frac{1}{|I|^{s+2}}\int_{Q_I^{\mathrm{up}}\cap\{\rho<|\zeta|<1\}} \mathcal{M}_{K,s,\varphi,a}(\zeta) dA(\zeta). \label{eq:HaKsrho_def} \end{align}

\begin{theorem}\label{thm:composition_DKs} Suppose $K$ satisfies \eqref{eq:K_cond1} and \eqref{eq:K_cond2} for some $0<\sigma<2$ and $\frac{\sigma}{2}\le s<\infty$, and let $\varphi : \D \to \D$ be analytic. Fix any standard dyadic system $\mathcal{D}$ on $\T$.

\begin{enumerate}[\rm (1)]
\item $C_\varphi : D_K^s \to D_K^s$ is bounded if and only if
\begin{equation}
\label{eq:Cphi_bounded_cond} \sup_{a\in\D} \norm{h_{a,K,s}^\varphi}_{\mathcal{B}_K^2(\mathcal{D})} < \infty. 
\end{equation}
\item $C_\varphi : D_K^s \to D_K^s$ is compact if and only if $C_\varphi$ is bounded on $D_K^s$ and
\begin{equation}
\label{eq:Cphi_compact_cond} \lim_{\rho\to 1^-}\sup_{a\in\D} \norm{H_{a,K,s,\rho}^\varphi}_{\mathcal{B}_K^2(\mathcal{D})} = 0. 
\end{equation}
\end{enumerate}

\end{theorem}

\begin{proof} (1) Assume that
\[
\sup_{a\in\D}\norm{h_{a,K,s}^\varphi}_{\mathcal{B}_K^2(\mathcal{D})} < \infty.
\]
Fix $a\in\D$ and set $\Phi(\zeta) = \mathcal{M}_{K,s,\varphi,a}(\zeta)$. By the fixed-grid estimate and truncation argument in Theorem~\ref{thm:diff-op}(i), with constants independent of $a$, we have
\[
\int_\D |f'(\zeta)|^2 \mathcal{M}_{K,s,\varphi,a}(\zeta)\, dA(\zeta) \lesssim \norm{h_{a,K,s}^\varphi}_{\mathcal{B}_K^2(\mathcal{D})} \norm{f}_{D_{K,*}^s}^2.
\]
Taking the supremum over $a\in\D$ in \eqref{eq:Cphi_area} gives
\[
\norm{C_\varphi f}_{D_{K,*}^s}^2 \lesssim \left(\sup_{a\in\D}\norm{h_{a,K,s}^\varphi}_{\mathcal{B}_K^2(\mathcal{D})}\right)\norm{f}_{D_{K,*}^s}^2.
\]
Since $|C_\varphi f(0)| = |f(\varphi(0))| \le |f(0)| + |f(\varphi(0))-f(0)| \lesssim \norm{f}_{D_K^s}$, $C_\varphi$ is bounded on $D_K^s$.

Conversely, suppose $C_\varphi : D_K^s \to D_K^s$ is bounded with norm $L>0$. Fix $a\in\D$. Replacing $f$ by $f-f(0)$ if needed, for every $f\in\dot{D}_K^s$ we have
\begin{align*}
 \int_\D |f'(\zeta)|^2 \mathcal{M}_{K,s,\varphi,a}(\zeta) dA(\zeta) &= \frac{(1-|a|^2)^s}{K(1-|a|^2)}\int_\D |(C_\varphi f)'(z)|^2 (1-|\varphi_a(z)|^2)^s dA(z) \\ &\le \norm{C_\varphi f}_{D_{K,*}^s}^2 \le L^2\norm{f}_{D_{K,*}^s}^2. 
\end{align*}
Using the necessity part of Theorem~\ref{thm:diff-op}(i) with $\Phi = \mathcal{M}_{K,s,\varphi,a}$ gives
\[
\norm{h_{a,K,s}^\varphi}_{\mathcal{B}_K^2(\mathcal{D})} \lesssim L^2.
\]
Taking the supremum over $a\in\D$ gives \eqref{eq:Cphi_bounded_cond}. (2) Assume that $C_\varphi$ is bounded on $D_K^s$ and that \eqref{eq:Cphi_compact_cond} holds. Let $\{f_n\}\subset D_K^s$ be a bounded sequence such that $f_n\to 0$ uniformly on compact subsets of $\D$. Then $f'_n\to 0$ uniformly on compact subsets of $\D$. Given $\epsilon>0$, choose $\rho\in(0,1)$ close enough to $1$ that
\[
\sup_{a\in\D}\norm{H_{a,K,s,\rho}^\varphi}_{\mathcal{B}_K^2(\mathcal{D})} < \epsilon.
\]
The fixed-grid estimate in Theorem~\ref{thm:diff-op}(i), applied to $\Phi(\zeta) = \mathbf{1}_{\{|\zeta|>\rho\}}\mathcal{M}_{K,s,\varphi,a}(\zeta)$, gives uniformly in $a$ and $\rho$:
\[
\int_{\{|\zeta|>\rho\}} |f'_n(\zeta)|^2 \mathcal{M}_{K,s,\varphi,a}(\zeta) dA(\zeta) \lesssim \epsilon \sup_n \norm{f_n}_{D_{K,*}^s}^2 \lesssim \epsilon,\qquad \forall a\in\D.
\]
For the interior part $\{|\zeta|\le\rho\}$, testing boundedness on $f_0(\zeta)=\zeta\in D_K^s$ yields
\[
\sup_{a\in\D}\int_\D \mathcal{M}_{K,s,\varphi,a}(\zeta) dA(\zeta) < \infty.
\]
Therefore:
\begin{align*}
 \sup_{a\in\D}\int_{\{|\zeta|\le\rho\}} |f'_n(\zeta)|^2 \mathcal{M}_{K,s,\varphi,a}(\zeta) dA(\zeta) &\le \left(\sup_{|\zeta|\le\rho} |f'_n(\zeta)|^2\right)\sup_{a\in\D}\int_\D \mathcal{M}_{K,s,\varphi,a}(\zeta) dA(\zeta) \\ &\longrightarrow 0 \qquad (n\to\infty). 
\end{align*}
Hence $\norm{C_\varphi f_n}_{D_{K,*}^s}\to 0$. Since $C_\varphi f_n(0) = f_n(\varphi(0))\to 0$, $C_\varphi$ is compact on $D_K^s$. Conversely, assume that $C_\varphi : D_K^s \to D_K^s$ is compact. If \eqref{eq:Cphi_compact_cond} fails, there exist $\rho_n\to 1^-$, $a_n\in\D$, and $c_0>0$ such that, on the fixed grid $\mathcal{D}$,
\[
\norm{H_{a_n,K,s,\rho_n}^\varphi}_{\mathcal{B}_K^2(\mathcal{D})} \ge c_0.
\]
As in Theorem~\ref{thm:diff-op}, construct $F_n = B_{b,0} G_n\in\dot{D}_K^s$ with $\operatorname{supp} G_n \subseteq \bigcup\{Q_I^{\mathrm{up}} : Q_I^{\mathrm{up}}\cap\{|\zeta|>\rho_n\}\neq\emptyset\}$. Then $\norm{F_n}_{D_{K,*}^s}\lesssim 1$, $F_n\to 0$ uniformly on compact subsets, and
\[
\norm{C_\varphi F_n}_{D_{K,*}^s}^2 \ge \int_{\{|\zeta|>\rho_n\}} |F'_n(\zeta)|^2 \mathcal{M}_{K,s,\varphi,a_n}(\zeta) dA(\zeta) \gtrsim 1.
\]
This contradicts the compactness of $C_\varphi$, which requires $\norm{C_\varphi F_n}_{D_K^s}\to 0$. Thus \eqref{eq:Cphi_compact_cond} must hold, completing the proof. \end{proof}
\section*{Declarations}

\noindent\textbf{Funding.} This work was supported by the National
Natural Science Foundation of China (Grant No.~12371131).

\medskip

\noindent\textbf{Conflict of interest.} The authors declare no
competing interests.

\medskip

\noindent\textbf{Data availability.} Data sharing is not applicable
for this article as no datasets were generated or analyzed during the
current study.

\medskip

\noindent\textbf{Use of Generative-AI tools declaration.} During the
preparation of this work, the authors used an artificial-intelligence
tool for language editing, \LaTeX{} formatting and local mathematical
reasoning. All mathematical content was written, checked, and approved
by the authors, who take full responsibility for the content of the
paper.

\end{document}